\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=23pt,headsep=8mm]{geometry}
\usepackage{microtype,booktabs,enumitem,xcolor}
\usepackage{tikz}
\usepackage{fancyhdr,titlesec}
\usepackage[bookmarksnumbered=true,linktoc=all]{hyperref}
\usepackage{bookmark,needspace}
\usetikzlibrary{arrows.meta}
\usepackage{array}
\usepackage[font=small,labelfont={bf,color=ink},labelsep=period]{caption}
\definecolor{accent}{HTML}{155967}
\definecolor{ink}{HTML}{182D38}
\definecolor{grayline}{HTML}{AABCC0}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Two Individually Continuum-Neutral Principles Determine the Continuum},
  pdfsubject={Set forcing, hereditary structures and large cardinals},
  pdfauthor={Serafim Batzoglou},pdfkeywords={forcing, continuum, proper forcing axiom, ladder systems, weak Kurepa trees}}
\setlist{leftmargin=2em,topsep=4pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection.}}{.5em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{15pt plus 4pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 1pt}{4pt}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{grayline}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\thepage}\renewcommand{\headrulewidth}{0pt}}
\newtheoremstyle{statement}{6pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{statement}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}

\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\CH}{\mathsf{CH}}

\newcommand{\PP}{\mathbb P}

\newcommand{\RR}{\mathbb R}
\newcommand{\JJ}{\mathbb J}

\newcommand{\forces}{\Vdash}

\newcommand{\restr}{\mathbin{\upharpoonright}}

\DeclareMathOperator{\otp}{otp}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\cf}{cf}

\DeclareMathOperator{\Add}{Add}

\newcommand{\PFA}{\mathsf{PFA}}
\newcommand{\HH}{\mathcal H}
\newcommand{\cc}{\mathfrak c}

\newcommand{\htn}{\mathop{\rm ht}\nolimits}
\newcommand{\osc}{\mathop{\rm osc}\nolimits}

\newcommand{\cl}{\mathop{\rm cl}\nolimits}
\newcommand{\BB}{\mathbb B}
\newcommand{\DD}{\mathbb D}
\newcommand{\EE}{\mathbb E}
\newcommand{\lad}{\mathcal L}
\newcommand{\cG}{\mathcal G}
\newcommand{\ii}{\mathbf 1}
\newcommand{\cK}{\mathcal K}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}}
\newcommand{\headerline}[1]{\par\addvspace{7pt}\noindent{\bfseries\color{ink}#1.}\enspace\ignorespaces}
\newcommand{\guideentry}[2]{\noindent\hyperref[#1]{\makebox[1.65em][l]{\ref*{#1}.}#2}\nobreak\hfill\pageref{#1}\par}
\title{Two Individually Continuum-Neutral Principles Determine the Continuum}
\author{Serafim Batzoglou}
\date{26 December 2026}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\rightmargin}{1.5em}}\item\small\noindent\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\begin{document}
\thispagestyle{firstpage}
\pdfbookmark[1]{Title and abstract}{title}
\noindent{\small\color{accent}\textsc{Set theory}\hfill 26 December 2026}\par
\vspace{2pt}
\noindent{\color{accent}\rule{\linewidth}{.75pt}}\par
\vspace{9pt}
{\centering\fontsize{20.6}{24.5}\selectfont\bfseries\color{ink}
Two Individually Continuum-Neutral Principles\\[2pt]
Determine the Continuum\par}
\vspace{7pt}
{\centering\large\href{https://orcid.org/0009-0009-1513-8452}{Serafim Batzoglou}\par}
\vspace{3pt}
{\centering\small Proof and manuscript developed with \textbf{GPT 6.3 Astra} in OpenAI Codex\par}
\vspace{5pt}
\begin{abstract}
The proper forcing axiom implies that there are exactly \(\aleph_2\)
real numbers. We recover this conclusion in \(\ZFC\) from two fixed
consequences \(P,Q\) of the axiom. Each alone leaves open every
possible position of the continuum in the aleph sequence. Start with
any universe containing a strongly inaccessible limit of measurable
cardinals. For each possible position we can force \(P\) with the
continuum at that position, and separately do the same for \(Q\).
We can also force both together. The two principles are \(\Pi_2\)
sentences over \((H(\omega_2),\in,\omega_1)\). Only our construction
of \(P\) with the continuum hypothesis uses the measurable cardinals.
A strongly inaccessible cardinal suffices in every other case.
Our Lean proofs verify the implications and construct the required
Boolean-valued models.
\end{abstract}

\section{Introduction}\label{intro}

The continuum is the number of real numbers. The continuum hypothesis
(\(\CH\)) says it is \(\aleph_1\), the first uncountable cardinal.
The proper forcing axiom (\(\PFA\)) implies it is \(\aleph_2\), the
next one.

Suppose we keep only those consequences of the proper forcing axiom
that allow the continuum to be \(\aleph_1\), or \(\aleph_2\), or \(\aleph_3\),
and so on through every possible value. How many of them do we need
to recover the size of the continuum?

Two suffice. Call them \(P\) and \(Q\). Starting from one suitable
universe of sets, the \emph{ground}, we can use forcing to obtain
an extension in which \(P\) holds and there are \(\aleph_1\) reals,
and another in which \(P\) holds and there are \(\aleph_3\) reals.
We can do the same for \(Q\). We can also obtain an extension
in which both hold. Yet \(\ZFC\) alone proves that whenever both
hold there are exactly \(\aleph_2\) reals. One principle cannot
suffice, since each allows both \(\CH\) and its failure.

Write \(\cc=2^{\aleph_0}\), \(\mu=\omega_1\) and
\(\HH=(H(\omega_2),\in,\mu)\), where \(H(\kappa)\) consists of the
sets of hereditary size less than \(\kappa\). Only \(\mu\) is named.
Both principles have the \(\Pi_2\) form
\(\forall x\,\exists y\,\varphi(x,y)\) over \(\HH\), where \(x,y\)
are tuples and all quantifiers in \(\varphi\) are bounded. We write
\(P\) for \(\HH\models P\) when the universe is clear.

An ordinal \(\eta\ge1\) is a \emph{possible index} if it is a
successor or has uncountable cofinality. K\"onig's theorem excludes
all other indices.

\begin{mainthm}[Final positions]\label{positions}
There are two \(\Pi_2\) sentences \(P,Q\) in the language of \(\HH\)
such that \(\ZFC\) proves
\[
                \PFA\ \Longrightarrow\ P\land Q\
                       \Longrightarrow\ \cc=\aleph_2 .
\]
Let \(V\) be any ground with a strongly inaccessible cardinal
\(\theta\). For every possible index \(\eta\) of \(V\) one can force
\[
                   Q\land\cc=\aleph_\eta .
\]
One can also force \(P\land\cc=\aleph_\eta\) for every such \(\eta\ge2\),
and for \(\eta=1\) as well if \(\theta\) is a limit of measurable
cardinals. At \(\eta=2\) one can force \(P\land Q\) together.
All these are set forcings over \(V\) preserving \(\omega_1\)
and making \(\theta=\omega_2\).
\end{mainthm}

The sentences are chosen before \(V,\theta,\eta\). The index
\(\eta\) is held fixed, but \(\aleph_\eta\) is computed anew in the
extension. At \(\eta\ne2\) the two extensions must be different,
and neither can satisfy \(\PFA\).
We call \(S\) \emph{continuum-neutral over \(V\)} if, for every
possible index \(\eta\) in \(V\), some set forcing over \(V\) forces
\(S\land\cc=\aleph_\eta\).

\subsection{Keeping the target cardinal}

In Theorem~\ref{positions} the new \(\aleph_3\) is larger than
the old \(\aleph_3\), since \(\theta\) becomes \(\aleph_2\).
We can also prescribe a ground cardinal as the target. In \(V\) put
\[
  \Lambda_\theta=\{\mu\}\ \cup\
     \{\lambda\ge\theta:\lambda\text{ is a cardinal and }\lambda^{\aleph_0}=\lambda\}.
\]

\begin{mainthm}[Ground cardinals]\label{labels}
Let \(P,Q,V,\theta\) be as in Theorem~\ref{positions}.
For every \(\lambda\in\Lambda_\theta\) there is a set forcing over
\(V\) giving \(Q\land\cc=\lambda\). For each such \(\lambda\ge\theta\)
there is also one giving \(P\land\cc=\lambda\). The latter conclusion
extends to \(\lambda=\mu\) if \(\theta\) is a limit of measurable
cardinals. At \(\lambda=\theta\) one forcing gives both sentences.
All these forcings preserve \(\omega_1\), make \(\theta=\omega_2\),
and preserve all ground cardinals and cofinalities at least \(\theta\).
\end{mainthm}

We make no claim that the large-cardinal hypotheses are necessary.
For \(\lambda\ge\theta\) the countable power bound is necessary to
preserve cardinals from \(\theta\) on (Section~\ref{assemble}).
Under GCH every ground cardinal \(\lambda\ge\theta\) of uncountable
cofinality is available. If \(\mu\le\cf^V\lambda<\theta\), the
final cofinality is \(\mu\).

For example, to obtain \(\cc=\aleph_{\omega_1}\) under GCH take
\(\lambda=\aleph^V_{\theta+\omega_1}\). The surviving cardinals
from \(\theta\) on start at \(\aleph_2\), and \(2+\omega_1=\omega_1\).
This target has cofinality \(\omega_1\) before and after forcing.
Already in the ground \(\lambda^{\aleph_1}>\lambda\), so we cannot
enumerate all \(\omega_1\)-sequences in \(\lambda\) slots.
Without GCH, passing from Theorem~\ref{labels} to
Theorem~\ref{positions} can involve preliminary collapses above \(\theta\).

\subsection{Moore's question}

Moore~\cite[Theorem~12.2 and Problem~14.4]{Moore} asks for two
\(\Pi_2\) sentences in this language, each separately forceable
with more than \(\aleph_2\) reals, which together imply that there
are at most \(\aleph_2\). Asper\'o, Larson and Moore~\cite[Theorem~1.2]{ALM}
had obtained a result at the other end. Their two \(\Pi_2\) sentences
\(A,B\) can separately hold with \(\CH\), using an inaccessible
limit of measurables for \(A\). Together they imply
\(2^{\aleph_0}=2^{\aleph_1}\), ruling out \(\CH\).

With \(\theta\) a limit of measurables, Theorem~\ref{positions}
allows \(\CH\) and arbitrarily large continua on each side.
A simpler pair answers Moore's question, but its first member
excludes \(\CH\).

\begin{mainthm}[The branch and reading principles]\label{moore}
There are fixed \(\Pi_2\) sentences \(\Phi,\Psi\) for \(\HH\) such that
\(\PFA\) implies both and \(\ZFC\) proves
\[
             \Phi\ \Longrightarrow\ \neg\CH,\qquad
             \Phi\land\Psi\ \Longrightarrow\ \cc=\aleph_2 .
\]
If \(\theta\) is strongly inaccessible and \(\lambda\ge\theta\)
is a cardinal with \(\lambda^{\aleph_0}=\lambda\), two set forcings
over this ground give \(\Phi\) and \(\Psi\), respectively, each with
\(\cc=\lambda\). Both preserve \(\omega_1\), make \(\theta=\omega_2\),
and preserve all cardinals and cofinalities at least \(\theta\).
At \(\lambda=\theta\) one forcing gives both principles.
\end{mainthm}

In particular, one may start with a supercompact \(\theta\) and GCH
and prescribe any regular \(\lambda>\theta\) on both sides.
Our first proof for these regular targets used a
\(\PFA\) preparation on the \(\Phi\) side and a separate diamond
preparation on the \(\Psi\) side, with \(\lambda^{<\theta}=\lambda\)
in the common ground. We give the more general proof throughout.
Only the proof of \(P\) with \(\CH\) uses the measurables.

\subsection{Why two new clauses are needed}

To count the reals we can count their descriptions, provided
every real has one. Fix a ladder system. In Theorem~\ref{moore}
a description consists of a triple of ordinals below \(\omega_2\)
and a branch of the tree it specifies. Each description gives at
most one real. Now \(\Phi\) bounds the number of branches per tree
by \(\aleph_1\), and \(\Psi\) ensures that every real has a description.
Hence the upper bound \(\aleph_2\cdot\aleph_1=\aleph_2\).
Under \(\CH\), however, the full binary tree of countable sequences
has just \(\aleph_1\) nodes and \(2^{\aleph_1}\) branches, violating
\(\Phi\).

To allow \(\CH\) on each side, try \(A\lor\Phi\) and
\(B\lor(\Psi\land\neg\CH)\). In two cases \(A\) bounds
\(2^{\aleph_1}\) by \(\aleph_2\). The branch count handles a third.
In the fourth, \(\Phi\land B\), we have neither the bound from \(A\)
nor the descriptions from \(\Psi\). We add one clause to each sentence and take
\begin{equation}\label{pair}
       P=A\lor(\Phi\land D),\qquad
       Q=(B\land U)\lor(\Psi\land\neg\CH).
\end{equation}
For each sequence \(X\) of \(\omega_1\) reals and each ladder system,
\(U\) asks for one function writing finite words along ladders to
predict each limit entry by a countable list. By \(D\), some limit
entry of any successfully predicted sequence is obtained from
earlier entries and the ladders by one of at most \(\aleph_2\) Borel
functions. If \(\cc>\aleph_2\), choose each entry to evade them all.
Thus \(D\) and \(U\) give the missing bound.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lcc@{}}
\toprule
 & \(B\land U\) & \(\Psi\land\neg\CH\)\\
\midrule
\(A\) & Triple and diagram counts & Triple count and \(\neg\CH\)\\[2pt]
\(\Phi\land D\) & Diagonalization using \(D,U\) & Branch count using \(\Phi,\Psi\)\\
\bottomrule
\end{tabular}
\caption{Each row together with each column implies \(\cc=\aleph_2\).
In the second row \(\Phi\) supplies the lower bound in both cases.}
\end{table}

The countable list serves two purposes. In the direct forcing
of \(Q\) with \(\CH\) it accommodates every value a name can take
in a certain countable model. We can therefore decide what to
write before we know which value will occur. The iteration adds
no reals and collapses the size of the old reals to \(\aleph_1\).
In a random extension some column of a successful list must give
a conditional atom. Recovering that atom gives a ground-model
Borel code. To express \(D\) without naming the ground, we show
how to read this code even with a new ladder system.

\begin{corollary}[A deduction from Theorem~\ref{positions}]\label{two}
Fix a ground \(V\) with GCH and a supercompact cardinal. Let
\(\Gamma_V\) consist of the \(\Pi_2\) sentences in the language of
\(\HH\) which follow provably in \(\ZFC\) from \(\PFA\) and which
are continuum-neutral over \(V\). The whole collection holds in
a single forcing extension of \(V\). The least size of a subcollection
sufficient in \(\ZFC\) to imply \(\cc=\aleph_2\) is two.
\end{corollary}

\begin{proof}
Use the usual forcing of \(\PFA\) from a supercompact
\cite[Theorem~31.21]{Jech} to realize the collection. A supercompact
is an inaccessible limit of measurables, as is seen by reflecting
measurability from a supercompactness embedding closed under
\(2^\theta\)-sequences for critical point \(\theta\).
Thus \(P,Q\in\Gamma_V\). Each member of \(\Gamma_V\) holds
in some extension with \(\CH\), so none suffices alone.
\end{proof}

The restriction to members of \(\Gamma_V\) matters. The single
sentence \(P\land Q\) is again \(\Pi_2\), but it cannot belong
to \(\Gamma_V\). The result concerns what a fragment of \(\PFA\)
can imply. It neither decides \(\CH\) in \(\ZFC\) nor singles out
an axiom to adopt.

\begin{center}
\begin{minipage}{.958\linewidth}
\small\setlength{\parindent}{0pt}
{\color{grayline}\hrule}\vspace{6pt}
{\color{ink}\textsc{Guide to the proof}}\hfill{\color{ink}\textsc{Page}}\par
\vspace{3pt}
\guideentry{reading}{How a branch certifies one real}
\guideentry{mixed}{The two sentences and the four cases}
\guideentry{compact}{Simultaneous readings for compact families of ladders}
\guideentry{depend}{Prediction in a random extension}
\guideentry{random}{Listing branches and coloring what remains}
\guideentry{prepare}{One preparation for the joint model and the random extensions}
\guideentry{trees}{Independent trees along paths}
\guideentry{iteration}{A forcing with finite chains at many levels}
\guideentry{master}{Amalgamation at successors and limits}
\guideentry{ch}{The two extensions with the continuum hypothesis}
\guideentry{assemble}{Ground cardinals and final positions}
\guideentry{lean}{Verification in Lean}
\vspace{6pt}{\color{grayline}\hrule}
\end{minipage}
\end{center}

\section{How a branch certifies one real}\label{reading}

A tree has domain a subset of \(\mu\) and heights below \(\mu\).
We allow empty levels and levels of size \(\mu\). Use a reflexive
partial order with a height function increasing strictly on strict
comparisons. Require below each node, including the node itself, a
unique predecessor of each height up to its own. These predecessors
are linearly ordered, by uniqueness applied below the higher one.
A \emph{branch} meets every level below \(\mu\) and is a downward
closed chain. A specialization of a subset of the tree assigns
natural numbers to its nodes, separating distinct comparable nodes.

\begin{definition}\label{phi}
\(\Phi\) asserts that every such tree \(T\) has a sequence
\((B_i:i<\mu)\) of branches or empty sets and a specialization of
\[
       R(T,\vec B)=\{t\in T:(\forall i<\htn(t))\ t\notin B_i\}.
\]
\end{definition}

\begin{lemma}\label{residual}
A list as in \(\Phi\) contains every branch. Conversely, for an
exhaustive list \(R(T,\vec B)\) has no uncountable chain.
In particular \(\Phi\) implies \(\neg\CH\).
\end{lemma}

\begin{proof}
For a missing branch choose for each nonempty row \(i\) a height
\(\alpha_i\) witnessing disagreement. Give blank rows value zero.
At every limit \(\delta\) closed under \(i\mapsto\alpha_i\), the
branch node of height \(\delta\) belongs to \(R(T,\vec B)\).
These nodes form an uncountable chain. Conversely an uncountable
chain generates a branch by downward closure. If listed at \(i\),
none of its nodes above height \(i\) remains. Finally, under \(\CH\)
the tree \(2^{<\mu}\) ordered by extension can be relabeled on \(\mu\)
and has \(2^{\aleph_1}\) branches.
\end{proof}

Simply asking that every branch occur on a proposed list would
put a universal quantifier after the existential one. The coloring
avoids it. It will also make the witness persist when the universe
changes.

\subsection{An ordinal triple reads a subset of \(\mu\)}

Use reals in \(2^\omega\), identified with subsets of \(\omega\).
Let \(\lad\) be the set of nonzero limit ordinals below \(\mu\).
A ladder system \(C\) assigns to \(\delta\in\lad\) a strictly
increasing cofinal sequence \(C_\delta:\omega\to\delta\). For
uniformity allow arbitrary rows with values at most \(\mu\) at
other countable ordinals. We identify a ladder with its range in
intersections.

Here is the oscillation of Caicedo and Veli\v ckovi\'c
\cite[\S\S3--4]{CV}. For \(x,y,z\subseteq\omega\), go through the
maximal intervals of \(\omega\setminus x\) in increasing order,
keeping just those \(I\) which meet both \(y\) and \(z\).
Write \(0\) if \(\min(I\cap y)\le\min(I\cap z)\), and \(1\) otherwise.
Denote the resulting word by \(\osc(x,y,z)\).

Fix \(\mu<a<b<c<\omega_2\). For countable \(X\subseteq Y\subseteq c\)
write \(Y_k=Y\cap k\) at the four cuts \(k=\mu,a,b,c\), and similarly
for \(X\). Suppose \(X_\mu<Y_\mu\) are ordinals and \(Y_\mu\in\lad\).
For \(\xi\in Y_k\) set
\[
 h_k^Y(\xi)=\min\{i:\otp(Y_k\cap\xi)\le C_{\otp(Y_k)}(i)\},
 \qquad n=n(X,Y)=|X_\mu\cap C_{Y_\mu}|,
\]
with minimum of the empty set taken to be zero. On a genuine
ladder the height counts entries strictly below the rank.
The \emph{forward test} for a real \(u\) is
\begin{equation}\label{scan}
 u\restr n\ \subseteq\
 \osc\bigl(h_a^Y[X_a]\setminus n,\ h_b^Y[X_b]\setminus n,\
                    h_c^Y[X_c]\setminus n\bigr).
\end{equation}
Thus the output must have length at least \(n\). Here \(n\) as a set
removes all smaller integers. We allow infinite outputs. The forcings
will give finite ones.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.65cm,y=.49cm,font=\small]
\fill[grayline!24](-.43,-.48) rectangle (1.48,2.48);
\draw[grayline,densely dashed](1.5,-.54)--(1.5,2.58);
\foreach \j/\lab in {0/z,1/y,2/x}{
 \draw[grayline](0,\j)--(14,\j);
 \node[anchor=east] at (-.65,\j) {\(\lab\)};
}
\foreach \i in {0,...,14}{
 \node[below,scale=.86] at (\i,-.45) {\(\i\)};
 \foreach \j in {0,1,2}{\fill[grayline](\i,\j) circle (1.05pt);}
}
\foreach \i in {2,7,13}{
 \draw[ink!55,line width=1pt](\i,-.39)--(\i,2.38);
 \fill[ink](\i,2) circle (2.6pt);
}
\foreach \i in {3,5,11}{\fill[accent](\i,1) circle (2.65pt);}
\foreach \i in {6,9,12}{\fill[accent](\i,0) circle (2.65pt);}
\node[above,accent] at (4.5,2.24){\(0\)};
\node[above,accent] at (10,2.24){\(1\)};
\end{tikzpicture}
\caption{A test of length two. After the shaded positions are removed,
the first occupied gap has \(3<6\), the next \(11>9\). The test
accepts exactly the reals beginning with \(01\).}\label{fig:osc}
\end{figure}

In Figure~\ref{fig:osc} the \(x\)-points separate the two bits.
This is the feature we shall use in arranging many tests at once.

A \emph{filtration} of \(c\) is an increasing continuous sequence
\((Y_\xi:\xi<\mu)\) of countable subsets covering \(c\), with
\(Y_\xi\cap\mu\) strictly increasing ordinals. Write
\(d(Y)=Y\cap\mu\) when this is an ordinal.
A \emph{direct reading} of \(r\) relative to \(C\) at \((a,b,c)\)
is such a filtration for which at every \(\nu\in\lad\), all
sufficiently late \(\xi<\nu\) pass~\eqref{scan} for \(X=Y_\xi\),
\(Y=Y_\nu\) and \(u=r\).

A \emph{reading of a key} \(E\subseteq\mu\) uses instead, at each
such \(\nu\), one real \(u_\nu\) presenting
\((d(Y_\nu),<,E\cap d(Y_\nu))\).
Use a bijection \(e:\omega\to d(Y_\nu)\). The bit at
\(2\pair{i}{j}\) records \(e(i)<e(j)\) and that at \(2i+1\)
records \(e(i)\in E\). Throughout,
\(\pair{i}{j}=j^2+i\) for \(i<j\) and \(i^2+i+j\) otherwise.

\begin{lemma}\label{unique}
For fixed \(C,a,b,c\) there is at most one directly read real and
at most one read key.
\end{lemma}

\begin{proof}
Two filtrations agree on a club of indices. Indeed each countable
node is contained in a node of the other sequence, so take limits
closed under the two choices of indices. At a limit point \(\nu\)
of this club the common earlier nodes have \(n(X,Y_\nu)\) tending
to infinity by continuity. Thus both target words agree at \(\nu\).
For a key, equality of the two presentations identifies the same
predicate on the same ordinal, since well-orders have no nontrivial
automorphisms. These heights are cofinal in \(\mu\).
\end{proof}

\subsection{The information on a path}

A key stores a tree \(K\) and, at each node \(s\), pieces of two
trees for every integer \(n\). To be specific, rank six-tuples of
countable ordinals by maximum, then lexicographically, as in
\cite[\S2]{I}. Every rank is countable. The following tuples have
rank in \(E\) exactly when the indicated fact holds.
\[
\begin{array}{ll}
 (0,s,0,0,0,0)&s\text{ belongs to }K,\\
 (1,s,t,0,0,0)&\text{the comparison from }s\text{ to }t\text{ is stored},\\
 (2,s,n,d,v,0)&v\text{ is in the piece at }(s,n,d),\\
 (3,s,n,d,v,w)&\text{the comparison from }v\text{ to }w\text{ is in that piece}.
\end{array}
\]
Here \(d<2\). Ignore unused bits. For \(K\) restrict comparisons to
its domain and add equality. For a branch \(p\) of \(K\), let
\(T(p,n,d)\) have domain the union of the domains along \(p\) and
relation the union of the comparisons along \(p\), restricted to this
domain and made reflexive. Require \(K\) and these unions to be trees.
For \(p\) to certify \(r\) require for each \(n\)
\begin{equation}\label{bit}
 \text{a branch of }T(p,n,r(n))\quad\text{and a specialization of }
                         T(p,n,1-r(n)).
\end{equation}
The heights are determined by the order, since a node's strict
predecessors have precisely its height as order type. No tree admits
both a branch and a specialization. Thus even an unintended path
certifies at most one real. Asking only for the branch on the
selected side would permit two full chains to certify either bit.

\begin{definition}\label{psi}
\(\Psi\) asserts that for each \(C\) and each real \(r\) there are
\(a,b,c\), a reading of a key \(E\) relative to \(C\) at that triple,
and a branch of the decoded tree certifying \(r\).
\end{definition}

Fix one ladder system in the universe. There are at most \(\aleph_2\)
triples and by Lemma~\ref{unique} at most that many keys.
By Lemma~\ref{residual} and~\eqref{bit}, under \(\Phi\) each contributes
at most \(\aleph_1\) reals. Under \(\Psi\) these cover all reals.
This proves the \(\ZFC\) implications of Theorem~\ref{moore}.
The choice of a ladder for this count takes place after satisfaction
of the sentences has been assumed.

\section{The two sentences and the four cases}\label{mixed}

\subsection{The principles of Asper\'o, Larson and Moore}

We give the conventions for \(A,B\) explicitly. References to
numbered results of~\cite{ALM} use the authors' Cornell manuscript,
in particular Definitions~2.1 and~2.2. Use triples \(a<b<c\) in
\((\mu,\omega_2)\) of cofinality \(\mu\). Use filtrations containing
\(\mu,a,b\) in the first node, with no last element at any of the
four cuts and strictly increasing suprema at each cut. Call these
filtrations good. One can thin a covering \(\omega_1\)-chain as in~\cite{ALM} to
this form when the cuts have cofinality \(\mu\). For the original
chain \((N_\xi)\), on a club of limit indices \(\nu\) we have
\(N_\nu\cap\mu=\nu\). Indeed close \(\nu\) both under the map
sending \(\xi<\mu\) to a stage containing it and under
\(\xi\mapsto\sup(N_\xi\cap\mu)+1\), and use continuity.
Close also under passage to larger nodes containing points
above the four suprema. Take a continuous subsequence on this
club, starting after the three constants occur. Eventual tests
at limits persist with the word indexed by the original height.

The test for \(A\) uses the same \(n\), but first forms the full
finite word \(\osc(h_a^Y[X_a],h_b^Y[X_b],h_c^Y[X_c])\) and
\emph{reverses} it before taking the prefix of length \(n\).
With indices starting at zero, reversal sends \(i\) to
\(\ell-1-i\) for length \(\ell\). The sets are finite because the
earlier ranks are bounded at each cut. We use the following statements.

\headerline{\(A\)}
For each \(C\) and \(g:\mu\to2\), some triple and good filtration
read a function \(u:\mu\to2^\omega\) by the reversed test. At
limit index \(\nu\) the word for all sufficiently late earlier
nodes is \(u(d(Y_\nu))\), in the sense of prefix agreement to
length \(n\). Each \(u(\delta)\) codes \(g\restr\delta\).

Here is the presentation convention for \(A\). For a real \(r\)
write \(i\mathrel{E_r}j\) if \(r(2^{i+1}(2j+1))=1\).
The real presents \(x\) if for some sequence of sets \(e\)
\[
       e(j)=\{e(i):i\mathrel{E_r}j\},\qquad
       x=\{e(i):r(2i+1)=1\}.
\]
We use the graph of the restriction as \(x\). Enumerating a countable
transitive set containing the elements of \(x\) suffices. For finite
domains one can include the natural numbers. This also allows
repeated labels. If \(e,e'\) witness presentations by the same
\(r\), induction on the rank of \(e(j)\) gives \(e(j)=e'(j)\)
for all \(j\). Thus \(x\) is unique. This convention permits the
transitive-closure codes of~\cite{ALM}. Only infinite limit
restrictions enter the oscillation test.

\headerline{\(B\)}
For every \(C\), triple and good filtration \((Y_\xi:\xi<\mu)\)
there is \(f:\mu\to 2^{<\omega}\) such that for every
\(\delta\in\lad\) the words on \(C_\delta\) write a diagram
as follows. Choose strictly increasing indices \(j_n\) with
limit \(\nu<\mu\). Put \(X_n=Y_{j_n}\) and
\(N=Y_\nu=\bigcup_n X_n\), requiring \(d(N)>\delta\).
For a surjection \(x:\omega\to N\) with
\((x_0,x_1,x_2)=(\mu,a,b)\), the diagram is the real \(z\) given by
\[
 \begin{aligned}
 z(\pair{i}{2n})=1     &\ \Longleftrightarrow\ x_i<x_n,\\
 z(\pair{i}{2n+1})=1   &\ \Longleftrightarrow\ x_i\in X_n .
 \end{aligned}
\]
The even columns recover equality as well as order, so repetitions
cause no ambiguity in the collapsed structure. To \emph{write}
\(z\) means that the words \(f(C_\delta(i))\) are eventually
initial segments of \(z\) and their lengths tend to infinity.
Equivalently they are finite-to-one and have union \(z\) after
finitely many omissions. This is a precise diagram convention for
the collapse in~\cite{ALM}. We require \(B\) only on good inputs.
Section~\ref{ch} gives the one-instance argument for this version.

\begin{lemma}\label{alm}
In \(\ZFC\), \(A\) implies \(2^{\aleph_1}=\aleph_2\), and
\(A\land B\) implies \(\cc=2^{\aleph_1}\).
\end{lemma}

\begin{proof}
Fix \(C\). The club comparison of Lemma~\ref{unique} applies to
the reversed test because common pairs of nodes give identical
words of unbounded tested lengths. Thus each triple determines
\(g\restr\delta\) for cofinally many \(\delta\), with agreement of
any two readings on a club of heights. There is at most one \(g\)
per triple. Count the triples and apply Cantor's theorem.

For the second assertion we give the argument of
\cite[Proposition~2.3]{ALM} with the precise diagrams above.
For each \(g\) choose a witness for \(A\), then apply \(B\)
to that filtration and call the resulting function \(f_g\).
At every \(\delta\in\lad\), \(f_g\restr\delta\) and the fixed \(C\)
determine \(z\) by uniqueness of the real written on \(C_\delta\).
In the collapsed structure one can compute all four order types,
the ranks of the earlier points and thus the reversed words
for \((X_n,N)\). Their tested lengths tend to infinity.
For each bit, all sufficiently late tests therefore give the bit
of the presentation of \(g\restr d(N)\). In particular
\(f_g\restr\delta\) determines \(g(\delta)\).

If \(\cc<2^{\aleph_1}\), weak diamond~\cite[Theorem~4.1(1)]{DS}
would now yield a contradiction by guessing this decoder and
taking the complement of the guess. We give a direct count. Code finite words injectively by reals, writing \(e\)
for the coding. Start with the sequence \(s_g\) whose entry at
\(\xi\) is the constant real of value \(g(\xi)\).
On sequences \(s:\mu\to 2^\omega\) use the operations
\[
 (Ls)(\xi)=s(\xi+1),\qquad (T_n s)(\xi)=e(f_{h_n}(\xi)),
 \qquad h_n(\zeta)=s(\zeta)(n).
\]
Record the value at zero of every finite composition applied to
\(s_g\), including the identity. This countable record determines
\(g\). Indeed, compare two equal records and induct on \(\xi\)
for all compositions at once. At a successor apply the preceding
equality to \(L\) of the sequence. At a nonzero limit the earlier
entries of \(T_n s\) determine the bit \(h_n(\xi)\), for every
\(n\), by the decoding just proved. Hence \(2^{\aleph_1}\le
\cc^{\aleph_0}=\cc\).
\end{proof}

\subsection{Predicting by a countable list}

Write \(z[j](k)=z(\pair{j}{k})\) for the \(j\)th column of a real.
For \(X:\mu\to2^\omega\), a \emph{prediction} \((C,f,z)\) consists
of a ladder system, a function \(f:\mu\to2^{<\omega}\), and reals
\(z_\delta\) for \(\delta\in\lad\). For each such \(\delta\) require
\begin{equation}\label{writing}
 \begin{gathered}
 f(C_\delta(i))\subseteq z_\delta\ \text{eventually in }i,\qquad
 |f(C_\delta(i))|\longrightarrow\infty,\\
 X_\delta=z_\delta[j]\quad\text{for some }j<\omega .
 \end{gathered}
\end{equation}
The column may vary with \(\delta\). The function \(f\) is the
same on the whole of \(\mu\). For example, at \(\delta=\omega\)
with \(C_\omega(i)=i\), setting \(f(i)=z_\omega\restr i\) offers
all the columns of \(z_\omega\) as possibilities for \(X_\omega\).
The constraint comes from making one assignment work along all
the ladders.

\headerline{\(U\)}
For every \(C,X\) there are \(f,z\) giving a prediction.

\headerline{\(D\)}
For every \(C,X,f,z\) giving a prediction there are a
\(\delta\in\lad\) and a real \(r\) directly read relative to this
\(C\) at some triple, such that
\begin{equation}\label{dependence}
                       X_\delta=F_r(C,X\restr\delta).
\end{equation}
Here \(r\) is a Borel code, specified below. The restriction to
earlier entries applies only to \(X\). In particular \(C_\delta\)
itself is available. We impose the code requirement even when
\(F_r\) is constant. Otherwise the constant function with value
\(X_\delta\) would make the statement vacuous.

\begin{lemma}\label{diagonal}
\(D\land U\) implies \(\cc\le\aleph_2\).
\end{lemma}

\begin{proof}
Fix \(C\). If \(\cc>\aleph_2\), build \(X\) by recursion, choosing
\(X_\delta\) at each limit outside the values in~\eqref{dependence}
for every directly read valid code. There are at most \(\aleph_2\)
such values by Lemma~\ref{unique} and uniqueness of evaluation.
Use zero elsewhere. A prediction supplied by \(U\) contradicts \(D\).
\end{proof}

\subsection{The codes and the quantifiers}\label{syntax}

For clarity we fix a particular coding. A real \(r\) specifies
bits \(r[t,i,j]=r(\pair{t}{\pair{i}{j}})\). At tag zero require a
map \(v:\omega\to\mu\) with
\[
           v(i)=\{v(j):r[0,i,j]=1\}.
\]
It is unique by induction on the ordinals on the left. Any countable
set of ordinal labels can be accommodated by enumerating a nonempty
countable initial segment containing them, with repetitions if needed.
The other tags describe a countable Boolean circuit. Gate \(i\)
is true exactly when all its inputs are false. The inputs are
\begin{itemize}
\item the flag \(r[1,i,0]\), or a gate \(j\) with \(r[2,i,j]=1\),
\item a bit \(X_{v(j)}(k)\) with \(r[3,i,\pair{j}{k}]=1\),
\item an equality \(C_{v(j)}(k)=v(l)\) with
 \(r[4,i,\pair{j}{\pair{k}{l}}]=1\).
\end{itemize}
Require \(v(j)<\delta\) for tag three, \(v(j)\in\lad\) for tag four,
and a countable ordinal rank strictly decreasing to each child gate.
The output bits are the truths at \(2k\). Induction on the ranks gives
uniqueness. Conversely countable disjunction and negation can be
built with these gates. Assign disjoint copies of subexpressions
to odd locations and put output roots at the even ones. Thus every
sequence of events in the \(\sigma\)-algebra generated by the displayed
coordinate tests has such a code. Indeed, the events with countable
expressions form a \(\sigma\)-algebra containing the generators.

\begin{proposition}\label{syntaxprop}
The two sentences of~\eqref{pair} are \(\Pi_2\) over \(\HH\), and
\(\ZFC\) proves that their conjunction implies \(\cc=\aleph_2\).
\end{proposition}

\begin{proof}
Use the L\'evy hierarchy, with a finite universal block, a finite
existential block and a bounded matrix. The ordinal \(\omega\) can
be universally supplied with the bounded test for the first nonzero
limit ordinal. Arithmetic graphs are checked by recursion equations.
For a universal input include all its format witnesses in that
block and guard the conclusion by their correctness. All legitimate
inputs have such witnesses. For example countability of nodes uses
enumerations, cofinality \(\mu\) uses strictly increasing cofinal
maps, and coverage and continuity of a filtration use its displayed
sequence. Every countable subset is then captured by regularity of
\(\mu\). No quantifier over the collection of all countable subsets
is needed. One can supply \(C_\delta(i)\) by the comparisons
\(C_\delta(i)<j\) for \(j<\mu\), testing an open final segment or the
empty row for the value \(\mu\).

All output data are existential. For \(\Phi\) these are the list and
coloring, with the residual test bounded by the node height. For
\(\Psi\) include the triple, filtration, key, path and the witnesses
in~\eqref{bit}. Check ranks of tuples by an order preserving numbering
without gaps, order types by isomorphisms and a scan bit by enumerating
the preceding occupied gaps below its starting integer. Require
both inclusions in every prescribed union or graph. For the reversed scan count occupied gaps to the right instead.
For \(A\) supply the sequences \(e\), checking the two displayed
set equalities in both directions. For \(B\) supply the indices,
the surjection and the two sorts of columns. Thus there is no
appeal to a predicate for well-foundedness of arbitrary relations.
For \(U\) supply \(f,z\) existentially. For \(D\) put them in the
universal block with \(C,X\), since~\eqref{writing} is bounded.
Supply the reading, ordinal labels, ranks and gate truths existentially.
All the required families have at most \(\mu\) entries of hereditary
size at most \(\mu\). They can be supplied as single sets in \(\HH\).

Finally \(\neg\CH\) is expressed by
\(\forall Y\,\exists x\,(x\subseteq\omega\land x\notin Y)\).
A set of all reals belongs to \(H(\omega_2)\) exactly under \(\CH\).
Equivalently, and in the literal formula used for \(Q\), for every
relation \(R\) on \(\mu\) there is a relation \(S\) on \(\mu\) whose
diagonal on \(\omega\) differs from every row of \(R\) restricted to
\(\omega\). This just says that no \(\mu\)-sequence lists the reals.
For either positive connective move the disjoint universal blocks
out together, followed by the existential blocks. For disjunction,
if both disjuncts fail, a pair of failing universal inputs witnesses
failure of the combined formula.

For the implication, if \(A\) holds, Lemma~\ref{alm} gives the upper
bound and either \(B\) gives equality or the other disjunct of \(Q\)
gives \(\neg\CH\). Otherwise \(\Phi\) gives \(\neg\CH\) and the upper
bound follows from Lemma~\ref{diagonal} or Theorem~\ref{moore}'s
branch count. These are the four entries of the table in the
introduction.
\end{proof}

\section{Simultaneous readings for compact families of ladders}\label{compact}

A single oscillation argument will be used twice. For the random
extension we need uniformity over compact sets of possible ladders.
For the forcing of \(\Psi\) we need to satisfy several tests chosen
outside a countable model. In both applications the word to be read
is fixed once the upper node is fixed.

In this section take regular cardinals \(\mu<a<b<c\) in the current
universe. They will cease to be cardinals when a generic filtration
covers \(c\). Say that a countable \(X\subseteq c\) has the required
\emph{shape} if it contains \(\mu,a,b\), has \(d(X)\in\lad\), and
has no last point at any cut. Write \(X\prec Y\) for inclusion with
strict increase of all four suprema, for sets of this shape.
Use the discrete topology on a countable ordinal \(\xi\) when taking
compact sets of ladders in \(\xi^\omega\).

\begin{lemma}[Simultaneous test]\label{sim}
Let \(M\) be a countable elementary submodel of a sufficiently large
\(H(\chi)\) containing the cuts. Suppose \(\mathcal W\in M\) is an
inclusion-unbounded family of countable subsets of \(c\) of the
required shape. Put \(Y=M\cap c\). At each of the four cuts \(k\)
take a nonempty compact family of ladders on \(\otp(Y_k)\).
For any real \(u\) there exists \(X\in M\cap\mathcal W\) passing
\eqref{scan} against \(Y\) for \emph{every} choice of one ladder
from each family. Neither the families nor \(u\) need belong to \(M\).

For any passing \(X\prec Y\) there is a finite \(s\subseteq X\)
such that all sets of the required shape between \(s\) and \(X\)
pass the same tests.
\end{lemma}

\begin{proof}
At any fixed position the range of a compact family is finite.
For every bound below the order type there is a common finite
position by which all the ladders have exceeded it, by compactness.
Consequently the heights at a fixed rank are bounded, and their
minimum tends to infinity as the rank increases cofinally.
On each bounded set of ranks there are just finitely many possible
height maps. This proves the last assertion. Retain a point of
\(X_k\) for each attained height of each possible map at \(a,b,c\).
At \(\mu\) retain the last counted ladder point for each possible
initial ladder segment giving a positive count. These finitely many
points keep all three sets and the cutoff unchanged. We call such
an \(s\) a guard.

\headerline{The game before the ladders are chosen}
In \(M\) choose for each finite \(s\subseteq c\) a member
\(W_s\in\mathcal W\) containing it. Fix in \(M\) countably many
finitary operations on \(c\) whose closure of each \(s\) contains
\(W_s\), using enumerations. Include the constants \(\mu,a,b\)
and operations ensuring the required shape, by closing under
successors on the cuts, the natural numbers, and enumerations of
countable ordinals. Denote closure by \(\cl\).

We give the game argument, adapting \cite[proof of Lemma~5]{CV}.
For \(\nu<\mu\), play \(\omega\) rounds. In each round take
\(k=a,b,c\) in that order. Player I gives a lower bound
\(l_{ik}<k\), strictly above the previous endpoint on that coordinate
if any. Player II responds with
\(l_{ik}\le p_{ik}<e_{ik}<k\). Player II wins if
\[
 Z=\cl(\nu\cup\{p_{ik}:i<\omega,\ k=a,b,c\})
 \quad\text{satisfies}\quad
 Z\cap\mu=\nu,\qquad Z\cap[e_{ik},l_{i+1,k})=\varnothing
\]
for every \(i,k\). Here \(\nu\) contributes all smaller ordinals.
Failure is witnessed in finitely many moves, so the game is determined.
Indeed, starting with the positions witnessing failure, close
transfinitely under positions where I can enter the set and those
where II cannot leave it. Inside the resulting set I can decrease
the entry rank until failure. Outside it II can stay outside.

Player II wins for a club of choices of \(\nu\). Otherwise fix
winning strategies for I on a stationary set of \(\nu\)'s. A single
rule dominates them all. Simulate each against the actual responses,
using a common upper bound for the prescribed moves. For the second
and third bounds take the supremum also over possible earlier
responses in the current round. These suprema are below the
respective cardinals by regularity and \(\mu<a<b<c\). Include the
previous endpoints plus one. Thus the three bounds can be announced
from the past rounds alone. Any win by II for these larger bounds
is a win against each simulated strategy, since the forbidden
intervals have only grown.

Take increasing elementary models \(N_i\) of size \(\aleph_1\),
containing the rule, the closure operations and the cuts, with
\(\mu\subseteq N_i\). Arrange that \(\zeta_{ik}=\sup(N_i\cap k)\)
has cofinality \(\mu\) with a continuous strictly increasing cofinal
sequence of length \(\mu\) in \(N_i\cap k\), the sequence as an
object and \(\zeta_{ik}\) belonging to \(N_{i+1}\).
For this, form each \(N_i\) as the union of a continuous elementary
chain of length \(\mu\), putting the preceding suprema into the next
model at each successor. The sequence of suprema works.
In a larger structure take a countable elementary \(L\) containing
all this data with \(\nu=L\cap\mu\) in the stationary set. This
choice uses the club of heights of countable elementary hulls.
Respond in round \(i\) by
\[
                 p_{ik}=\zeta_{ik},\qquad
                 e_{ik}=\sup(L\cap\zeta_{i+1,k}).
\]
The bounds are in \(N_i\) by induction. The endpoint is the
\(\nu\)th term of the sequence for \(\zeta_{i+1,k}\), hence belongs
to \(N_{i+1}\), and strictly exceeds \(p_{ik}\). This puts the
finite history in \(N_{i+1}\). All the \(p_{ik}\) belong to \(L\),
so \(Z\subseteq L\) and \(Z\cap\mu=\nu\). The next lower bound is
below \(\zeta_{i+1,k}\), and every member of \(L\) below that
ordinal is strictly below \(e_{ik}\). This keeps the closure out of every forbidden interval and
contradicts the strategy for \(\nu\).

\headerline{Choosing the finite play}
In \(M\) take a club of winning \(\nu\)'s and corresponding
strategies for II. For first-round bounds all zero, the endpoints
over these strategies have a common strict upper bound on each
coordinate in \(M\), by regularity. Take \(\nu\) on the club in
\(M\) so high that the minimum count of ladder entries below \(\nu\)
at the \(\mu\)-cut exceeds every possible height of these bounds.
This is possible since \(M\cap\mu\) is a limit point of the club.
Let \(N\) be the maximum such count below \(\nu\).
Use the chosen strategy for the first round and \(N\) more rounds.

All moves in this finite play can be taken in \(M\). In a coding
round take the \(a\)-bound with minimum height greater than \(N\)
and than all heights of the preceding endpoints. For a zero, choose
the \(b\)-bound above the \(a\)-endpoint in all heights, then the
\(c\)-bound above the \(b\)-endpoint in all heights. For a one, first
fix a prospective \(c\)-bound above the \(a\)-endpoint in all
heights. With this move fixed, all possible \(c\)-endpoints as
the \(b\)-move varies have a common strict bound in \(M\) below
\(c\), since \(b<c\) and the strategy and history belong to \(M\).
Take the \(b\)-bound with minimum height greater than the maximum
height of this common bound, then use the prospective \(c\)-move.
Always respect earlier endpoints on the same coordinate.
These choices use cofinal growth of the minimum height on \(M\cap k\).

Let \(Z'\in M\) be the closure using only \(\nu\) and the finitely
many chosen points. Continue the play with next bounds above
\(\sup(Z'\cap k)\) and the last endpoints, then legally forever.
Since the strategy wins, \(Z'\cap\mu=\nu\). On each other cut
every point of \(Z'\) lies in one of the played intervals
\([l_{ik},e_{ik})\), each hit by \(p_{ik}\). The initial round
disappears under every cutoff. In each subsequent round all the
\(a\)-heights precede both other groups, which occur in the prescribed
order, before all heights of the next round. Thus each coding round
contributes exactly one occupied gap. The first \(n\le N\) bits
are correct for every quadruple. Take a guard \(s\) at \(Z'\).
Then \(s\subseteq W_s\subseteq Z'\) and \(W_s\in M\), as required.
\end{proof}

\subsection{A proper forcing and its compression}

A request consists of reals \(u_\delta\) for \(\delta\in\lad\) and
nonempty compact families \(\cK(\delta,j)\) of ladders on \(\delta\),
increasing with \(j<\omega\). Represent each family by its pruned
finitely branching tree of initial segments, including for every
\(\xi<\delta\) a depth by which all segments exceed \(\xi\).
A solution is a good filtration, with the cofinality requirements
on the triple omitted, passing the forward test at every limit
node \(Y\) for \(u_{d(Y)}\). For each \(j\) a tail of earlier nodes
must pass for all independent choices from
\(\cK(\otp(Y_k),j)\), \(k=\mu,a,b,c\). The tail may depend on \(Y,j\). Thus the quantifiers are
\(\forall j\,\exists\xi_0\,\forall\xi>\xi_0\) below the limit
index, with one \(\xi_0\) working for the whole compact family at
that \(j\).

\begin{lemma}\label{propercompact}
For a given request there is a proper forcing adding a solution at
any three specified increasing regular cardinals above \(\mu\).
In a model of \(\PFA\) every request has a solution at some
\(\mu<a'<b'<c'<\omega_2\).
\end{lemma}

\begin{proof}
Order the empty sequence and continuous \(\prec\)-increasing chains
of the required shape of countable successor length by end extension.
At each limit index already present impose the solution tests.
A successor node covering any prescribed countable subset of \(c\)
can be appended, by taking a countable elementary hull containing
that set and the last node and projecting to \(c\).

Fix a countable elementary \(M\) containing the data, a condition
in \(M\), and put \(Y=M\cap c\). Enumerate the dense open sets in
\(M\) and the points of \(Y\). At step \(j\), form in \(M\) the
unbounded family of projections \(R\cap c\) of countable elementary
models of a sufficiently large fixed intermediate structure
containing the current condition, the forcing, cuts, next point
and dense set. Apply Lemma~\ref{sim} at \(Y\) to the four families
of index \(j\). Take a passing projection with \(R\in M\), choosing
a witness by elementarity. The guard belongs to \(R\), being a
finite subset of it. In \(R\) append a node covering the guard
and the next point, then extend into the dense set. All newly
appended nodes are contained in \(R\cap c\), contain the guard
and pass the tests against \(Y\). They lie strictly below \(Y\)
on all cuts since they belong to \(M\).

The union followed by \(Y\) is a condition by coverage and the
increase of the compact families. It extends an internal member of
each dense set, proving properness. The generic union covers \(c\)
and has length \(\mu\) by strict increase of the heights and their
unboundedness. In particular it collapses \(c\) to size \(\mu\).

For \(\PFA\) ask only for coverage of the countable ordinals and
\(\mu,a,b\). The directed family gives a chain of length \(\mu\).
Its union \(S\) has size \(\mu\). Collapse \(S\) in its ordinal
order to \(c'=\otp(S)\), taking \(a',b'\) to be the images of
\(a,b\). The collapse fixes \(\mu\) and everything below it.
All projected order types and all ranks in the nodes are preserved,
so the image chain solves the same request. This proves the second
assertion.
\end{proof}

Solutions persist in any further \(\mu\)-preserving extension.
For any two relevant nodes, the earlier ranks on each cut are
bounded below the upper order type. At a finite depth given by the
bounds in the request, every branch of the compact tree has passed
all these ranks. All tests therefore reduce to finitely many tuples
of prefixes. Every old prefix in a pruned tree had a branch, so the
same tests cover new paths.

\begin{corollary}\label{solves}
If every request has a solution with \(c<\omega_2\), then
\(\Psi\) and \(D\) hold. In particular both follow from \(\PFA\).
\end{corollary}

\begin{proof}
Take singleton families from the prescribed \(C\).
Constant words give direct readings of every real. For \(D\)
read a code of the constant function with value \(X_\omega\),
and take \(\delta=\omega\). For \(\Psi\), given \(r\), use as \(K\)
a single chain of length \(\mu\). On its one branch put a chain of
length \(\mu\) on side \(r(n)\) and the empty tree on the other
side, for each \(n\). For example store the entire relation in
the first piece. Choose the key \(E\) so obtained and for every
\(\delta\in\lad\) take \(u_\delta\) presenting \(E\cap\delta\)
on \(\delta\). A solution gives the required reading.
\end{proof}

\section{Prediction in a random extension}\label{depend}

Write \(\BB_I\) for the measure algebra of the fair-coin product
on \(2^I\), using Baire sets modulo null sets. Its forcing consists
of the positive elements, ordered by inclusion modulo null sets.
We allow \(I=\varnothing\). Forcing statements of Boolean value one
will also be described as holding almost surely.

\begin{lemma}[Dependence on earlier reals]\label{atom}
Let \(W\) be any ground. In a \(\BB_I\)-extension, if \((C,f,z)\)
predicts \(X\), there are \(\delta\in\lad\) and a real \(r\in W\)
coding a function with \(X_\delta=F_r(C,X\restr\delta)\).
\end{lemma}

\begin{proof}
Fix names and restrict to a positive condition forcing the hypothesis.
Work in \(W\) with normalized measure \(m\) on this condition. Treat
the coordinates of the names as measurable variables by choosing
representatives. An ordinal-valued coordinate has countable essential
range by the countable chain condition (ccc). We will make only
countably many simultaneous almost sure assertions at any fixed
ordinal.

Let \(\cG=\sigma(C,X)\) and \(\cG_\delta=\sigma(C,X\restr\delta)\),
generated by the coordinate tests of Section~\ref{syntax}.
For a cylinder \(E\) specifying finitely many words of \(f\),
choose a \(\cG\)-measurable version of \(\EE(\ii_E\mid\cG)\).
It uses only countably many \(X\)-indices. Indeed the events using
countably many generators form a \(\sigma\)-algebra, and rational
cuts suffice for real variables. Fix a countable ordinal strictly
bounding these indices for each \(E\). On a club of \(\delta\)'s
the bounds for all cylinders on indices below \(\delta\) lie below
\(\delta\), by closure under countably many functions of finite
tuples. For any such \(\delta\in\lad\),
\begin{equation}\label{conditioning}
 \EE(\ii_E\mid\cG)\text{ has a }\cG_\delta\text{-measurable version}
       \quad(E\in\sigma(C,f\restr\delta)).
\end{equation}
For intersections of a cylinder with a \(C\)-event, take the latter
factor outside the conditional expectation. This is a generating
intersection-closed family. The assertion extends by complements
and disjoint countable unions. In particular the dependence of
\(C_\delta\) on new randomness causes no loss in~\eqref{conditioning}.

Fix one such \(\delta\). It is important that the choice of
\(\delta\) depended on the names and the condition, before seeing
the random point. Compute \(Z_j\), column \(j\) of the
real written along \(C_\delta\), with a default on failure. This
is \(\sigma(C,f\restr\delta)\)-measurable by~\eqref{writing}.
For every finite word \(s\) choose a \(\cG_\delta\)-measurable version
\[
                    q_j(s)=\EE(\ii_{\{s\subseteq Z_j\}}\mid\cG).
\]
Outside one null set these weights are nonnegative, start at one
and add under binary splitting. Since \(X_\delta\) is
\(\cG\)-measurable,
\[
 q_j(X_\delta\restr n)
 =\EE(\ii_{\{Z_j\restr n=X_\delta\restr n\}}\mid\cG)
 \ \downarrow\ \EE(\ii_{\{Z_j=X_\delta\}}\mid\cG)
 \quad\text{almost surely}.
\]
The success events over \(j\) cover a set of measure one. Hence
almost everywhere some \(j\) has positive limit \(p\).

We need not select this \(j\) from the earlier data. Consider all
triples \(j,h,t\) with \(h\) positive rational and \(t\) a finite
word. At each length at least \(|t|\), search for a unique extension
of \(t\) of that length having weight \(>h\), returning the resulting
path if coherent and a default otherwise. These countably many
outputs are \(\cG_\delta\)-measurable. At a point with limit \(p>0\),
choose \(0<h<p\) and a prefix \(t\) of \(X_\delta\) with
\(q_j(t)<p+h\). At each longer length the true prefix has weight
at least \(p\) and all competitors together have weight less than
\(h\). One of the outputs is therefore \(X_\delta\).

Use versions on the uncompleted generated \(\sigma\)-algebra, changing
null sets if necessary. The coding argument of Section~\ref{syntax}
supplies a real of \(W\) for each output. Its evaluation in the
extension has the specified Boolean bits by induction on the gates,
since countable joins represent countable unions. The countable
join of the events that a candidate succeeds has value one.
\end{proof}

\begin{lemma}\label{old}
Suppose every compact request of Section~\ref{compact} has a
solution below \(\omega_2\) in \(W\). In any \(\BB_I\)-extension of
\(W\), every real of \(W\) has a direct reading relative to every
ladder system of the extension. In particular \(D\) holds there.
\end{lemma}

\begin{proof}
Take a name for \(C\), totalized by a default ladder system if
necessary, and fix \(r\in W\). For each \(\xi\in\lad\) choose a
cofinal sequence \(b_i\) there. For each \(j\), restrict the
\(k\)th value of the named ladder to a finite set with probability
of a miss less than \(2^{-j-k-4}\), and choose a finite depth by
which \(b_i\) has been exceeded with failure probability less than
\(2^{-j-i-4}\). Impose all these requirements and strict increase.
This is a closed subset of a product of finite sets consisting
entirely of cofinal ladders. Its probability is at least
\(1-2^{-j-1}\). Take finite unions through \(j\) to get an
increasing compact request, with all words \(r\).

In \(W\) take a solution. In the random extension the ladder at
each fixed \(\xi\) belongs to some one of these compact sets with
Boolean value one. This holds for all \(\xi\) by taking the meet
of these values, without intersecting uncountably many sets of
representatives. At a limit node of the solution take the largest
of the four required indices \(j\). The corresponding tail passes
all tests, also on new paths by finite determination. This gives a
direct reading. Apply Lemma~\ref{atom} to obtain \(D\).
\end{proof}

\section{Listing branches and coloring what remains}\label{random}

We next prepare \(\Phi\) for a random extension. Laver~\cite{Laver}
developed the specialization argument for random reals. See also
Switzer~\cite[Theorem~2.7]{Switzer} for wide trees. Lambie-Hanson
and Stejskalov\'a~\cite[Theorem~5.5]{LHS} show that after adding
random reals over a model of \(\PFA\), every tree of height and size
\(\aleph_1\) is B-special in Baumgartner's sense. We give the
preparation for the particular list and coloring of Definition~\ref{phi}
from an inaccessible. Treating the list as a list of names avoids
any cardinal arithmetic assumption on the set of all branch names.

\subsection{A closed forcing after a small random algebra}

For \(|I|\le\mu\), write \(\BB=\BB_I\) and let \(m\) be its measure.
The positive elements are covered by \(\mu\) linked sets. Indeed,
approximate a positive event in measure so closely by a finite union
of basic cylinders that it occupies more than half this union.
Group events by the approximations. There are at most \(\mu\)
approximations, and two events in the same group intersect in
positive measure.

\begin{lemma}\label{split}
Assume \(\cc>\aleph_1\) and let \(\DD\) be countably closed.
In the \(\BB\)-extension the ground order \(\DD\) adds no branch
to any tree on a subset of \(\mu\) in that extension.
\end{lemma}

\begin{proof}
Suppose \((b,d)\) in \(\BB\times\DD\) forces a new branch through
a tree named over \(\BB\). After forcing with \(\BB\) below \(b\),
two independent copies of \(\DD\) below \(d\) force the two
corresponding branches to differ. A rectangle forcing equality
would make the first side decide each membership question, by
independence of the second side. This would give an old branch.

Commute the product, first using \(\DD\times\DD\). It adds no
countable sequences of ordinals, so the Baire codes and their
measures are unchanged and \(\BB\) is still ccc. Below \((d,d)\)
the condition \(b\) forces disagreement, hence disagreement at
some fixed countable level, by bounding a name for the first
difference using ccc. The bound can depend on the two closed
generics. Thus below \((e,e)\) for any \(e\le d\) we can choose
two extensions of \(e\) which together decide such a bound.

Repeat along the finite binary strings and fix one countable level
above all the splitting bounds. Down each ground binary path choose
a lower bound in \(\DD\), then in the product decide the node
there by strengthening this lower bound and refining \(b\).
Record the node and a linked set containing the refined random
condition. There are only \(\mu\) possible records, so two paths
give the same record. Their random conditions have a common
refinement. In the product of the two closed forcings with this
random condition the nodes agree above their split, a contradiction.
This argument uses closure only in the original universe.
\end{proof}

\subsection{Coloring a name by finite approximations}

\begin{lemma}\label{color}
Suppose \(\BB\) forces that a partial order on a subset of \(\mu\)
has linearly ordered countable predecessor sets and no uncountable
chain. There is a ccc forcing producing a specialization name for
this order over the random algebra, in the sense made precise below.
\end{lemma}

\begin{proof}
For distinct labels \(i,j\) let \(p(i,j)\) be the probability that
both occur and are comparable. At trial \(n<\omega\) use finite maps
\(g:\mu\rightharpoonup\omega\), ordered by extension, satisfying
\begin{equation}\label{cost}
 \sum_{\substack{i\in\dom(g),\ i<j\\ g(i)=g(j)}}p(i,j)
                     <\frac{1}{n+1}\qquad (j\in\dom(g)).
\end{equation}
Here \(i<j\) is the ordinal order of labels. Take the finite support
product of the trials. A fresh color always permits a new assignment.

We prove the countable chain condition. From an uncountable family fix the finite trials
used and a common positive margin in all inequalities. Take a
\(\Delta\)-system of the unions of the finite domains, with matching
partial maps on the root. Thin so that the petals are successive
blocks of the same finite size above the root. If they are empty we
are done. Two petals with all cross probabilities sufficiently small
give compatible conditions. Indeed new terms are charged only to
the later petal and their number per inequality is bounded by the
petal size.

Suppose instead that some \(\epsilon>0\) works for every pair
of blocks in the sense that there is a cross probability at least
\(\epsilon\). For fixed \(i\) only countably many labels can have
positive probability of being strict predecessors of \(i\). This
uses ccc, since a name for a countable set of ordinals is covered
by a ground countable set. Fix a uniform ultrafilter on the block
indices \(\mu\). For each earlier block choose a point \(i\) in it
and a position in later blocks such that on an ultrafilter-large
set of \(\beta\)'s
\[
                        m(i<_{T} y_\beta)\ge\epsilon ,
\]
where \(y_\beta\) occupies the chosen position and \(<_{T}\) is
the named strict order. This follows by discarding the countably
many possible reverse comparisons and making a finite choice.
Restrict to uncountably many chosen \(i\)'s with the same position.

For each such \(i\) take the weak-star ultralimit \(w_i\) in
\(L^\infty(m)\) of the indicators of \(i<_{T}y_\beta\).
Equivalently, integrate against each \(L^1\) function and use the
duality of \(L^1\) and \(L^\infty\). Then \(0\le w_i\le1\),
\(\int w_i\,dm\ge\epsilon\), and \(w_i\) vanishes where \(i\)
is absent. On the event that a given finite \(F\) of these points
is an antichain, \(\sum_{i\in F}w_i\le1\) almost everywhere.
Test against nonnegative functions supported there, using the
linearly ordered predecessors of each \(y_\beta\).

In the random extension take the chosen labels with
\(w_i>\epsilon/2\). This set has finite width bounded by
\(\lceil 2/\epsilon\rceil\), since a finite counterexample could
be decided as a ground finite set. It is uncountable with positive
probability. Otherwise a countable ground set would cover it, although
each of the uncountably many labels occurs with positive probability.
A poset of width at most \(k<\omega\) is a union of \(k\) chains.
Indeed, in the compact space of \(k\)-colorings require distinct
colors on incomparable pairs. Each finite set of requirements
is satisfiable by the finite Dilworth theorem.
This contradicts the hypothesis and proves ccc.

The generic functions \(g_n\) are total and satisfy the inequalities
on all finite restrictions. In any universe with these same
probabilities, the probability of a conflict of \(j\) with some
earlier label at trial \(n\) is at most \(1/(n+1)\), by finite
unions and countability of \(j\). Thus with Boolean value one
each present \(j\) has a first conflict-free trial \(n(j)\).
Assign the color \((n(j),g_{n(j)}(j))\), coded by an integer.
Comparable labels cannot have the same color.
\end{proof}

For the trivial algebra this also proves ccc of the ordinary finite
specializing order of any such tree. Indeed at trial zero the
constraint is just separation of comparable points. One may restrict
domains to the actual tree, since any common extension restricts
to one on the tree.

\subsection{A persistent witness for one table}

Represent a name for a tree by a table of Boolean values for its
domain, comparison and height relations on \(\mu\). A table is
valid if it gives a tree with Boolean value one. Similarly code
the list and the residual coloring by their graphs. In all these
tests the indices of quantification are fixed ordinals below or
equal to \(\mu\), or natural numbers.

\begin{lemma}\label{persist}
In a \(\mu\)-preserving extension, old Baire codes induce a
measure-preserving embedding of the old algebra into the new,
preserving all old joins. Validity of old tables and of old list
and coloring witnesses is absolute between the two universes.
\end{lemma}

\begin{proof}
Probabilities of finite Boolean combinations of old Baire codes
are absolute. For instance start with finite cylinders and induct
over the well-founded codes, approximating a countable union by
its increasing finite unions. In a joint computation the change
in measure is at most the sum of the errors in the finitely many
arguments. Equivalently each event has a code as a liminf of
clopens with summable approximation errors, and probabilities of
finite patterns of these codes are computed by countable limits
from cylinder measures. This gives the embedding and preservation
of countable operations. An old join has a countable subjoin
of equal value by ccc, and the old upper-bound comparisons persist.
Consequently the image is the join also in the new algebra.
Apply this at each Boolean operation in the bounded table tests,
including deletion using indices below a node height. The same
argument works for inclusion of a subcube by coordinate projection.
\end{proof}

\begin{proposition}\label{onetable}
For a valid table on \(|I|\le\mu\), after making \(\cc>\aleph_1\)
one can add a persistent list and residual coloring by a countably
closed forcing followed by a ccc forcing. One may include in the
closed step a collapse of any given nonzero ordinal onto size
at most \(\mu\).
\end{proposition}

\begin{proof}
Work where \(\neg\CH\) holds. Take the set of all \(\mu\)-vectors
of Boolean values forced to represent a branch or the empty set.
Every possible branch has such a name, using the empty set outside
a condition. By countable partial functions on \(\mu\) enumerate
this set, including the desired ordinal as a separate summand
whose entries are treated as blanks. This is the closed order
\(\DD\). In the \(\DD\)-extension, \(\BB\) forces the resulting
list exhaustive. Indeed, force first with \(\BB\). Lemma~\ref{split}
says that after the ground collapse every branch was already
present, and every corresponding old vector is enumerated.
Commutation is legitimate since \(\DD\) adds no Baire codes.

By Lemma~\ref{residual} the remaining partial order has no
uncountable chain. Use Lemma~\ref{color} over the collapse extension.
Its finite inequalities give the required Boolean coloring there
after adjoining the trial functions. The probabilities used here
are unchanged by Lemma~\ref{persist}. We need exhaustiveness only
before forcing with the trials. Afterwards the list and coloring
themselves persist.
\end{proof}

\begin{corollary}\label{pfaproof}
\(\PFA\) implies \(\Phi,\Psi,D\), and hence \(P,Q\).
\end{corollary}

\begin{proof}
Under \(\PFA\), \(\CH\) fails by the dense sets for a Cohen real
avoiding each member of a purported \(\mu\)-list. For an ordinary
tree use the closed listing step with the trivial algebra, followed
by finite specialization of the remainder. This is a proper
two-step forcing. For each \(i<\mu\) require a decision of the
list entry there. For each node require decisions of all earlier
list entries up to its height and a color if residual. These sets
are dense by closure in the first step and density of coloring a
node in the second. A directed family supplied by \(\PFA\) gives
a list and a consistent residual coloring, since any two decisions
have a common strengthening in the family. This yields \(\Phi\).
Apply Corollary~\ref{solves} and Lemma~\ref{residual} for the rest.
\end{proof}

\section{One preparation for the joint model and the random extensions}\label{prepare}

We isolate a counting argument that will be used on both sides of
Theorem~\ref{labels}. Forcings are ordered with stronger conditions
smaller. A condition is generic for a countable elementary model
\(M\) if the intersection with \(M\) of each dense set in \(M\)
is predense below it. We use the usual club of models containing
the indicated parameters.

\begin{lemma}[Local names]\label{local}
If \(\PP\) is proper of size at most \(\lambda=\lambda^{\aleph_0}\),
there is a ground list of at most \(\lambda\) total names which in
every extension covers all functions from \(\omega\) to \(\lambda\).
The same holds for reals and for ladders at any fixed countable
limit.
\end{lemma}

\begin{proof}
Use all countable codes of triples \((n,p,\xi)\) with \(p\in\PP\)
and \(\xi<\lambda\), reading the label of a condition in the generic
filter at \(n\), with defaults for missing or conflicting answers.
For any name and condition take a countable elementary model
containing them and a sequence of maximal antichains deciding
each value. Pass to a master condition below the given one. The
countable intersections of the antichains with the model now suffice
by predensity. This proves coverage densely below every condition.
For a ladder use ground enumerations of its ordinal and a valid
default. In this argument predensity for an internal maximal antichain
follows by applying genericity to its downward closure and taking
witnesses in the model. The same proof, retaining all ordinal labels
in the countable traces, shows that proper forcings cover countable
sets of ordinals by old countable sets.
\end{proof}

\begin{proposition}\label{joint}
Let \(\theta\) be strongly inaccessible. There is a proper
\(\theta\)-cc preparation of size \(\theta\) giving a universe \(W\)
with \(\omega_2=\theta\) and
\[
               W\models\Phi\land\Psi\land D .
\]
For every ground cardinal \(\lambda\ge\theta\) with
\(\lambda^{\aleph_0}=\lambda\), in \(W\) the algebra
\(\BB_{\lambda\times\omega}\) forces
\(\Phi\land D\) and \(\cc=\lambda\).
\end{proposition}

\begin{proof}
Use a countable support iteration of length \(\theta\).
Schedule three kinds of requests, each coded by \(\mu\) many bits.
\begin{enumerate}
\item For a compact request collapse the size of the stage ordinal
to at most \(\mu\) by countable conditions, then use
Lemma~\ref{propercompact} at three regular cardinals between \(\mu\)
and \(\theta\). For an invalid request just make the collapse.
\item For a tree table on the trivial algebra, first add the current
\(\aleph_2\) many Cohen reals by finite conditions, then perform
Proposition~\ref{onetable} including the stage ordinal in the collapse.
For an invalid table use just the collapse after the Cohen forcing.
\item Do the same for a tree table on \(\BB_\mu\).
\end{enumerate}
The Cohen step ensures \(\neg\CH\) afresh whenever the splitting
argument needs it. Each finite procedure is proper. Use Shelah's
countable support iteration theorem~\cite[Theorem~31.15]{Jech}.

Here are the size and bookkeeping details, also used in
Section~\ref{ch}. At every bounded stage the prefix has a dense
presentation of hereditary size below \(\theta\).
A forcing of size less than \(\theta\) preserves inaccessibility
there, by the chain condition and the bound
\(2^{|\PP|\cdot|\alpha|}\) on subset names at infinite
\(\alpha<\theta\). In particular the set of Boolean branch vectors
and all orders of the next finite procedure have size below
\(\theta\) in the respective models. Present the next step on
an ordinal below \(\theta\), bounding its possible sizes by
regularity and the small prefix. For names of labels allow all
mixtures along maximal antichains of the prefix, totalizing by a
top element. There are fewer than \(\theta\) choices. These names
suffice by replacing each coordinate by an equivalent name under
its prefix. Countable supports at any bounded stage keep the
number of conditions below \(\theta\). At \(\theta\) supports are
bounded and the presentation has size at most \(\theta\).

For the chain condition use the following form of the
\(\Delta\)-system argument. For a regular \(\kappa>\mu\) with
\(\rho^{\aleph_0}<\kappa\) for infinite \(\rho<\kappa\), a
\(\kappa\)-sequence of countable subsets of \(\kappa\) has a
\(\Delta\)-subsystem of size \(\kappa\). On indices of cofinality
\(\mu\), press down a bound for the part below the index, thin to
a fixed such part, and recursively space the indices beyond all
previous sets. Apply this at \(\theta\) to the supports, and thin
to an identical restriction through a prefix covering the root.
The disjoint tails unite over that prefix. This proves \(\theta\)-cc.

A final table can be named using \(\mu\) antichains of size less
than \(\theta\), so occurs in a bounded prefix. This applies to
the trees of finite ladder segments and their bounds, and to
Boolean tables since each Baire value is given by a countable code
on coordinates below \(\mu\). Each prefix has fewer than \(\theta\)
such names. For example reserve \(\theta\) later slots per prefix
by partitioning \(\theta\) into \(\theta\) unbounded sets. Evaluate
the names there, with defaults on invalid inputs. Validity of a
compact table is checked by its finite branching, pruning and
displayed bounds. Validity of a Boolean table is absolute by
Lemma~\ref{persist}. Thus no final valid input was skipped as
invalid, and all the required witnesses persist. The collapses and
chain condition give \(\omega_2=\theta\).

In \(W\) the trivial tables yield \(\Phi\) itself. Singleton
compact requests give \(\Psi\) and \(D\) by Corollary~\ref{solves}.
Thus \(\cc=\theta\) and \(P,Q\) hold together.
For the further random forcing any name for a tree, made total
with empty default, uses at most \(\mu\) coordinates in its Boolean
table. Enlarge to \(\mu\) coordinates and relabel in \(W\).
The witness prepared for that table gives one for the original
name by Lemma~\ref{persist}. This proves \(\Phi\) in the random
extension, and Lemma~\ref{old} gives \(D\).

By Lemma~\ref{local} the preparation preserves
\(\lambda^{\aleph_0}=\lambda\) for each indicated ground \(\lambda\).
In \(W\) the random algebra on \(\lambda\times\omega\) has size
at most \(\lambda\) by countable coding, hence at most \(\lambda\)
nice names for reals by ccc. The \(\lambda\) coordinate reals
are pairwise distinct, since each equality event has measure zero.
This proves the assertion.
\end{proof}

\section{Independent trees along paths}\label{trees}

We turn to the second extension above \(\theta\). Here it is
essential to have many branches through one tree. At each stage
we shall use fresh branches to code all reals of the preceding
universe, and arrange a reading of the same key for all its ladder
systems. There will be no last stage, since even one more Cohen
real could introduce a ladder system for which no reading had
been arranged.

\subsection{Two preparations}

Assume that \(\theta\) is strongly inaccessible,
\(\lambda>\theta\) and \(\lambda^{\aleph_0}=\lambda\).
First obtain \(\CH\), if necessary, by countable partial maps
from \(\mu\) to the old reals, ordered by extension.
This countably closed forcing adds no reals and has size below
\(\theta\), so it preserves inaccessibility of \(\theta\), cardinals
and cofinalities at least \(\theta\), and the countable power
at \(\lambda\). Denote this intermediate ground by \(V_0\).

In \(V_0\) fix regular \(\tau_j<\theta\) for \(0<j<\theta\)
strictly increasing with \(j<\tau_j\), and regular cuts satisfying
\begin{equation}\label{cuts}
 \mu<a_i<b_i<c_i<\tau_{i+1},\qquad
 i<a_i,\qquad \sup_{0<j\le i}|H_j|<a_i \quad (i<\theta),
\end{equation}
where \(H_j=H(\tau_j)^{V_0}\). Choose the objects recursively
using inaccessibility. We keep these transitive sets fixed.

Now force with countable partial functions
\(\lambda\times\mu\to\mu\). The forcing is countably closed and
\(\omega_2\)-cc by \(\CH\) and the countable \(\Delta\)-system
argument of Section~\ref{prepare}, thinning also to equal values
on the root. It preserves all cardinals and cofinalities.
The columns are pairwise different by density and give at least
\(\lambda\) subsets of \(\mu\) by coding graphs.
One column gives \(\diamondsuit_\mu\). For each \(\delta<\mu\)
decode the entry there by a fixed surjection from \(\mu\) onto
\(\mathcal P(\delta)\) of \(V_0\). Given a club name and a subset
name, descend for \(\omega\) steps. Force at each step a club
point above the preceding column domain and all preceding points,
then decide the subset up to this point by countable closure.
The union has no entry at the supremum \(\delta\) of the points
and forces \(\delta\) into the club. Fill the entry with the
decided initial segment.

Call the resulting model \(V_1\). It satisfies
\[
 \CH,\quad\diamondsuit_\mu,\quad 2^{\aleph_1}\ge\lambda,\quad
 \lambda^{\aleph_0}=\lambda,\quad
 \rho^{\aleph_0}<\theta\quad(\rho<\theta).
\]
Here \(\theta\) is a regular limit cardinal. Every countable subset
of \(H_j\) in \(V_1\) belongs to \(H_j\), since the second preparation
added no countable sequences. Recomputing \(H(\tau_j)\) in \(V_1\)
could violate the size bound in~\eqref{cuts}.

\subsection{One key for all the branches}

For the argument of Section~\ref{reading} the key has to store
the pieces of every tree before we choose which bits to write.
We give the diamond construction needed for this purpose.
Compare the more general families indexed by branches in Brodsky,
Rinot and Yadai~\cite[Theorem~5.5]{BRY}. In a node forcing longer
nodes are stronger conditions.

\begin{lemma}\label{independent}
In \(V_1\) there is a key \(E\) for \(K=2^{<\mu}\), relabeled on
\(\mu\), such that for distinct triples \((p,n,d)\) with
\(p\in2^\mu\), \(n<\omega\), \(d<2\), the corresponding
\(T(p,n,d)\) are normal splitting trees of height \(\mu\) with
countable levels, and every finite product on distinct triples
is ccc.
\end{lemma}

\begin{proof}
For each binary segment \(s\) of length \(\alpha<\mu\) build a
nonempty countable layer \(L_s\subseteq\omega^\alpha\), with
restriction onto \(L_{s\restr\beta}\) at every \(\beta<\alpha\).
Start at the empty word and append all natural numbers to each
old word at successors, for both binary successors. For a path
\(p\) let \(T_p\) be the union of its layers ordered by initial
segment.

At limit \(\delta\) use the diamond guess, when valid, for a finite
nonempty list of distinct segments \(s_l\) of length \(\delta\)
and a dense subset of the product of their trees below \(\delta\).
Work on these layers together. Start one chain above each earlier
node of each tree. There are countably many tasks, to raise each
chain past each \(\beta<\delta\) and to extend every tuple choosing
one chain in each tree into the guessed dense set. At any finite
step the required extensions exist by the projection property and
density. Take the unions as the new layers. Every tuple of new tops
extends a member of the dense set. On unmentioned segments just
perform the covering tasks.

For precision, fix in advance injections into \(\mu\) for the
countable words and their finite tuples, possible by \(\CH\).
Use disjoint ordinal codes for the arity, the individual path bits
at indexed positions and membership of tuples in a proposed dense
set. At \(\delta\) read the bits below \(\delta\) and inspect only
tuples of actual earlier nodes on the indicated paths. Ignore
an invalid guess. To see why this suffices, fix finitely many
distinct full paths and a maximal antichain in their product.
Let \(D_0\) be its downward closure in forcing order. For each
tuple fix an extension in \(D_0\) and an antichain member extended
by that extension. Encode the paths and \(D_0\) together.
There is a club of \(\delta\)'s above the separation heights on
which all path bit codes for positions below \(\delta\), all
tuple codes below that height on these paths, and the heights
and codes of their chosen witnesses are below \(\delta\).
Indeed below each countable height there are only countably many
such tuples. Close under the resulting countable bounds. At a
correct guess on this club the initial product sees a dense set.
Every tuple of new tops therefore extends an antichain member of
heights below \(\delta\). Any product condition can be extended
to heights at least \(\delta\), so no other antichain member is
possible. This proves ccc.

To incorporate the extra indices, turn \((p,n,d)\) into a binary
path by marking just position \(2n+d\) in the first \(\omega\)
bits and putting \(p(\beta)\) at \(\omega+\beta\). Its restriction
to \(\alpha\) is determined by \(p\restr\alpha,n,d\). At each
\(s=p\restr\alpha\) store for \(n,d\) the resulting layer and
all comparisons to its words from earlier layers. Use the fixed
labels of the countable words. Along a full path the unions give
exactly the required trees. All the data fit in the one key of
Section~\ref{reading}.
\end{proof}

Choose \(\lambda\) distinct paths and partition them into
\(\theta\) blocks of size \(\lambda\), one for each \(i<\theta\).
Fix once and for all \(u_\delta\) presenting \(E\cap\delta\)
on \(\delta\), for \(\delta\in\lad\).

\subsection{The forcing for the bits at one stage}

In the extension by the prefix \(\PP_i\) to be defined below,
suppose every finite product of trees on distinct unused indices
is ccc. List the prefix reals with repetitions in \(\lambda\) slots
using Lemma~\ref{local}. Assign the \(i\)th block of paths to these
slots bijectively. Let \(B_i\) be the finite support product which
for the real \(r\) assigned to \(p\), at every \(n\), forces with
\[
           T(p,n,r(n))\ \times\ \mathop{\rm Spec}(T(p,n,1-r(n))).
\]
Here \(\mathop{\rm Spec}\) is finite specialization into \(\omega\).
Include also \(\Add(\omega,\lambda)\), the finite partial binary
maps on \(\lambda\times\omega\).

\begin{lemma}\label{block}
\(B_i\times U_0\) is ccc for every finite product \(U_0\) of
distinct trees from later blocks, including the empty product.
\end{lemma}

\begin{proof}
For a finite set of factors take first the node forcings together
with \(U_0\). Their product is ccc and preserves ccc of each tree
to be specialized since the product with that further tree is
ccc. No product here uses the same tree twice. A cofinal branch through a splitting tree would give an
uncountable antichain by splitting off the branch at each level.
Hence the trees to be specialized still have no uncountable chain.
Their finite specializing orders have product the specializing
order of the disjoint sum, ccc by the trivial case of
Lemma~\ref{color}. The finite conditions and their order are
absolute. This proves the finite product assertion. Thin finite
supports to a \(\Delta\)-system and use compatibility on the root,
including the common \(U_0\) factor. Cohen conditions may be thinned
to pairwise compatible ones in the same argument.
\end{proof}

\section{A forcing with finite chains at many levels}\label{iteration}

We define \(\PP_\alpha\) for \(0\le\alpha\le\theta\) in \(V_1\).
At a successor the order over the prefix is a finite chain forcing
times \(B_i\). The conditions are related to the decorated chains
of Mohammadpour~\cite[Theorem~2.7]{Moh}. We need a common chain for
all earlier ladders and compatibility with all future tree products.
At a limit, finitely many countable sets determine the nodes at
all levels. Their accumulation levels are part of the condition.

\subsection{Traces}

A generator is \((j,x)\), where \(0<j<\theta\) and \(x\) is a
countable subset of \(H_j\). Its active levels are
\[
 S(j,x)=\cl_{(0,j]}\{k+1:k\in x\cap j\},
\]
using ordinal topological closure. Require \(j\in S(j,x)\).
The trace has node \(x_h=x\cap H_h\) at each active \(h\).
Since \(x_h\cap h=x\cap h\), this node generates exactly the
restriction through \(h\). Thus every restriction of a trace
through an ordinal cut is empty or generated by its last node.

Require \(d(x)=x\cap\mu\in\lad\), the height of every projection.
At an active successor \(h=i+1\) require that \(x_h\) contain
\(\mu,a_i,b_i,c_i\) and that \(x_h\cap c_i\) have the shape of
Section~\ref{compact}. At limit levels only the height requirement
is imposed. At a common level write \(x<_{h}y\) if
\[
                d(x)<d(y),\qquad x\in y,\qquad x\subseteq y,
\]
and at a successor require also strict increase of the suprema
on the four cuts. Membership and inclusion are both useful.
Membership will put an entire earlier node inside a model, while
inclusion keeps the elements of a guard there.

A countable elementary model \(M\) containing the construction
parameters has a trace through \(\alpha\). Its active set is the
closure of \(\{i+1:i\in M\cap\alpha\}\) in \((0,\alpha]\), with
nodes \(M\cap H_h\). It is empty or generated by its last node,
since the set is bounded below \(\theta\), and at an active
successor \(i+1\) we have \(i\in M\). No requirement that an
active limit belong to \(M\) is imposed.

\subsection{Conditions and the four rows}

A condition of \(\PP_\alpha\) is a union of finitely many traces
with last levels at most \(\alpha\), forming a chain under \(<_{h}\)
at each level. Equal nodes are identified and the choice of
generators is forgotten. There are also the following data at
successor levels \(h=i+1\le\alpha\), with only finitely many
nonempty entries in total.
\begin{enumerate}
\item At each node \(x\) and at a formal bottom point, a finite
decoration \(d_h^*(x)\subseteq H_h\). Every strictly higher node
at that level must contain all members of the decoration.
The bottom point is available even when there are no nodes.
\item At a node \(y\), a finite set of tests \((\dot C,t)\) with
\(t<d(y)\) and \(\dot C\) one of the prescribed \(\PP_i\)-names
below. For each lower actual \(x\) with \(d(x)>t\) require the
forward test for \(x\cap c_i,y\cap c_i\) at \(a_i,b_i,c_i\)
relative to \(\dot C\), with word \(u_{d(y)}\).
\item An entry of \(B_i\), given by a ground label for the
finite data of the condition. An absent entry denotes the top.
\end{enumerate}
Every check involving a name at \(i+1\) must be forced by the
restriction through \(i\). Extend by adding nodes, enlarging
decorations and test sets, and strengthening the block conditions
as forced by the stronger prefix. All trace, decoration and label
data belong to \(V_1\). In particular a label for a block specifies
the finite indices, nodes, colors and Cohen bits. One can decide
the finitely many required bit choices by strengthening the prefix.
Distinct ladder names may be kept as distinct labels even when
their evaluations coincide.

At stage \(i\) use the inductive assumptions that \(\PP_i\) is
proper and of size at most \(\lambda\). Lemma~\ref{local} gives
the list for \(B_i\) and lists of names for individual ladders.
Fix a default system. Replace its rows on any set of at most four
members of \(\lad\) by names from these lists. Use all resulting
names, at most \(\lambda\) in number. In a prefix extension, given
a system \(C\) and an upper node \(y\), one label agrees with \(C\)
at the ordinals
\begin{equation}\label{rows}
            d(y),\quad\otp(y\cap a_i),\quad
                 \otp(y\cap b_i),\quad\otp(y\cap c_i).
\end{equation}
Use one replacement for coincident ordinals. The label works for
\emph{every} lower node, including nodes inserted later. This is
the point which removes the need to count full ladder names.

\subsection{Restrictions and successor quotients}

\begin{lemma}\label{splice}
Restriction through \(\beta\le\alpha\) is a projection onto
\(\PP_\beta\) with the natural complete inclusion. If \(G_i\)
is \(\PP_i\)-generic, the quotient at \(i+1\) is forcing equivalent
to \(Q_i\times B_i\), where \(Q_i\) consists of the finite chains,
decorations and tests at level \(i+1\) described above, with
the following allowed nodes. A ground node is allowed if it
generates a legal trace and its trace through \(i\), without
extra data, belongs to \(G_i\).
\end{lemma}

\begin{proof}
For a condition \(q\), each tail generator projects to a trace
already present in \(q\restr\beta\). Any stronger prefix therefore
unites with the old tail. Induct on the levels. At successors the
same tail checks are still forced by the stronger prefix, and at
limits all requirements are on the retained projections. This
also gives a condition represented by finitely many generators,
using those of the new prefix and the old generators reaching
above it. At the top level of the quotient finitely many allowed
nodes have their earlier traces covered by one member of \(G_i\).
All true finite tests and block requirements are forced by a
member of \(G_i\), which can be taken below these traces by
directedness. Thus the finite data lift. The same argument lifts
a common extension below specified representatives, retaining
their prefixes. Forgetting the prefix gives the asserted quotient.
\end{proof}

\subsection{The chain conditions}

We make the induction explicit. At \(\alpha<\theta\) we prove
\(\PP_\alpha\) is \(a_\alpha\)-cc, at \(\theta\) that it is
\(\theta\)-cc. At every stage we prove properness, preservation of
ccc of finite products of distinct unused trees and size at most
\(\lambda\). The model argument for the two preservation assertions
is in Section~\ref{master}. There is no dependence on properness
of a stage to choose labels for that same stage.

The size bound follows at once from finite generation. There are
at most \(\theta\) generators by~\eqref{cuts} and the countable
power bounds in \(V_1\), and at most \(\lambda\) choices for each
extra entry using earlier stages. For a successor \(i+1\), the
\(a_i\)-cc preserves regularity of \(a_i,b_i,c_i,a_{i+1}\).
In the prefix extension \(Q_i\) is a union of fewer than
\(a_{i+1}\) centered sets. Fix just the nodes and decorations,
of which there are fewer than \(a_{i+1}\) possibilities by
\eqref{cuts} and \(H_{i+1}\)'s closure under countable subsets in
\(V_1\). Tests on identical nodes unite freely. Lemma~\ref{block}
now gives \(a_{i+1}\)-cc for the quotient, hence for the two steps.

At a nonzero limit \(i<\theta\), fewer than \(a_i\) finite
generating families are possible, including generators at \(i\).
In a proposed antichain of size \(a_i\) thin to identical traces.
By regularity and \(i<a_i\) bound all extra data through some
\(\beta<i\) on a subfamily of the same size. Compatible restrictions
through \(\beta\) then suffice, since the remaining bare traces
are identical. The earlier chain condition gives such a pair.

At \(\theta\) apply the countable \(\Delta\)-system argument to
the active levels together with levels of extra data. Bound the
root by \(\beta<\theta\). The \(a_\beta\)-cc gives two compatible
restrictions. Over a common strengthening unite their disjoint
tails. Each projection through the cut has been kept, and each
later check is preserved as in Lemma~\ref{splice}. This proves
the final chain condition.

\section{Amalgamation at successors and limits}\label{master}

Throughout the induction take countable elementary submodels of
sufficiently large structures, containing the defining sequences,
orders and forcing relations in use. One may take nested ambient
structures so all elementary submodels chosen inside another
structure refer to a fixed smaller one. For each \(\alpha\) let
\(U_0\) range over the ground finite products of distinct trees
in blocks with indices \(\ge\alpha\), including the trivial product.

\begin{proposition}\label{masterprop}
Suppose \(\alpha,U_0\in M\). If \(q\in\PP_\alpha\) contains the
trace of \(M\) through \(\alpha\), then \((q,s)\) is generic for
\(M\) in \(\PP_\alpha\times U_0\) for every \(s\in U_0\).
Moreover every \(p\in\PP_\alpha\cap M\) can be extended by adding
this trace without extra data.
\end{proposition}

The last assertion holds directly. The support of \(p\) is countable
and belongs to \(M\), hence is contained in \(M\). Any active
successor is active in the model trace. Any active limit of \(p\)
is approached by its active successors in \(M\), so is active there
as well. At a common level \(h\) each old node lies in \(M\cap H_h\)
and is a subset thereof, since it is countable and belongs to
\(H_h\). Heights and cut suprema are strictly smaller than those
of the model node by elementarity. Finite decorations are contained
in that node. The new nodes impose no tests.

The proposition implies properness by taking \(U_0\) trivial.
It also implies preservation of ccc of \(U_0\). Given a name
for a maximal antichain and a condition \(p\) forcing this, take
\(M\) containing the data and add its trace to \(p\). Below \(p\)
the pairs deciding an antichain member extended by their
\(U_0\)-coordinate are dense, by maximality. Include the pairs
incompatible with \(p\) on the first coordinate to get a dense
set in \(M\). If a stronger condition forced a member outside
\(M\), decide it to be \(s\), and apply the proposition at that
strengthening paired with \(s\). A compatible internal pair would
give a distinct compatible antichain member, impossible. Thus the
antichain is forced countable below the master. The zero stage of
the proposition follows from ccc of the ground products.

\subsection{A test at an internal node can be external}

Fix \(\alpha=i+1\in M\). Work in \(V_1[G_i]\) with the prefix
master in \(G_i\). Put \(N=M[G_i]\) and \(m=M\cap H_{i+1}\).
Then \(N\) is elementary in the corresponding extension structure
and \(N\cap V_1=M\) on the ground objects under discussion.
For the latter assertion take maximal antichains deciding the
ground value of a name in \(M\), with defaults off the event of
such a value. Master genericity puts a decision in \(M\).
Elementarity follows in the same way by taking names for witnesses
in the ground structure. By Lemma~\ref{splice}, \(m\) is an allowed
node and \(N\cap c_i=m\cap c_i\).

We prove that for any ccc order \(S\in N\), every
\((q,s)\in Q_i\times S\) with \(m\) in the chain is generic for
\(N\). Take any strengthening, still denoted \((q,s)\), and a dense
\(D_0\in N\). The nodes strictly below \(m\) are members of \(m\),
and their decorations and the bottom decoration are finite subsets
of \(m\). Form \(q_0\in N\) from those lower nodes and decorations,
including the bottom, dropping \emph{all} tests. A test at such a
node could have a label outside \(N\). We must arrange that it
survives any insertions made in meeting \(D_0\).

For every actual old node \(x\le_{i+1}m\), including \(m\), choose
a finite guard \(b_x\subseteq x\cap c_i\) for all tests at nodes
\(z\ge_{i+1}m\) strictly above \(x\) triggered at \(x\).
For each such test \(x\) passes by validity. Take the union of
the individual guards from Lemma~\ref{sim}. In particular guards
at lower nodes protect against tests at \(m\) itself. At \(m\)
only tests strictly higher up are covered. All guards belong to
\(N\).

In \(N\) form the family of projections \(R\cap c_i\) of countable
elementary \(R\) containing \(Q_i,S,D_0,q_0\), the cuts and these
guards, using a fixed intermediate structure. Apply Lemma~\ref{sim}
against \(m\cap c_i\) to the finitely many systems tested at \(m\),
all with word \(u_{d(m)}\). At a cut use the finite set of ladders
occurring there, or a singleton if the test list is empty. Take
\(R\in N\) with passing projection, hence \(R\subseteq N\).
It need not be an allowed ground node. Take a guard
\(b\subseteq R\cap c_i\) for the simultaneous tests there.
It belongs to \(R\), and \(b_m\subseteq R\).

In \(R\) strengthen \(q_0\) by placing \(b_x\) in the decoration
immediately preceding each actual \(x\) of \(q_0\), and \(b\cup b_m\)
in the last decoration, using the bottom when needed. Call this
\(q^*\). Each new requirement lies in the next old node when
there is one. Outside \(R\) restore the dropped tests to \(q^*\),
obtaining \(q^+\). They are legal since the lower nodes have
not changed.

\headerline{Reflecting the insertions}
Take \((v,t)\in D_0\) below \((q^+,s)\).
If \(q_0\) has a greatest actual node \(l\), retain the finite
set \(F\) of \emph{all} nodes of \(v\) strictly below \(l\).
Each is a member of the countable set \(l\in R\), so \(F\in R\).
If there is no \(l\), omit this requirement. In \(R\) form
\[
 A_0=\{t'\in S:\exists v'\le q^*\ ((v',t')\in D_0
              \text{ and the nodes of }v'\text{ below }l\text{ are }F)\}.
\]
This set contains \(t\). Choose in \(R\) an antichain contained in
\(A_0\) maximal there for incompatibility in \(S\). It is countable,
hence contained in \(R\). Some member \(t'\) is compatible with
\(t\) and therefore with \(s\). By elementarity choose its witness
\(v'\) in \(R\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.78cm,font=\small]
\draw[grayline,very thick] (0,0)--(0,4.65);
\draw[accent,line width=1.15pt] (0,.12)--(0,1.5);
\draw[accent,dashed,line width=1.15pt] (0,1.5)--(0,3.35);
\foreach \i/\t in {0.12/{x_0},1.5/{l},3.35/{m},4.65/{z}}{
 \fill[ink](0,\i) circle (2.45pt);
 \node[left] at (-.12,\i) {\(\t\)};
}
\foreach \i in {.56,1.04,2,2.54,2.88}{
 \draw[accent,fill=white,line width=.7pt](0,\i) circle (2.4pt);
}
\node[anchor=west,align=left] at (.55,.8) {Below \(l\), reflect the exact set of nodes.\\
The restored tests see the same insertions.};
\node[anchor=west,align=left] at (.55,2.42) {Above \(l\), new nodes contain \(b\cup b_m\).\\
They lie inside \(R\), which passes the tests at \(m\).};
\node[anchor=west,align=left] at (.55,4.02) {At \(m\), the guard \(b_m\) protects tests\\at higher nodes such as \(z\).};
\end{tikzpicture}
\caption{Amalgamation at one level. Solid points are old nodes.
Open points indicate possible insertions from the reflected condition.}
\label{fig:master}
\end{figure}

Unite \(v'\) and \(q\). The nodes of \(v'\) are ground objects in
\(N\), hence members of \(m\) and subsets of it. Their heights
and cut suprema are strictly below those of \(m\). Their decorations
are contained in \(m\). The lower nodes and decorations of \(q\)
were retained. All tests of \(v'\) remain valid when higher nodes
are appended. The dropped tests of \(q\) below \(m\) hold because
the entire pattern below \(l\) agrees with that in \(v\).

For an insertion in an old interval ending at \(x\le_{i+1}l\),
the preceding decoration puts \(b_x\) in the insertion. If it
triggers a test at or above \(m\), so did \(x\), and the guard
applies. Every new node above \(l\), or every new node if \(l\)
is absent, contains \(b\cup b_m\) and is contained in \(R\cap H_{i+1}\).
Its projection passes the tests at \(m\) by the guard at \(R\cap c_i\),
and the triggered tests strictly higher up by the guard at \(m\).
This proves compatibility with the member \((v',t')\) of \(D_0\cap N\).

\headerline{Return to the ground}
Use \(S=B_i\times U_0\), ccc by Lemma~\ref{block} and the induction
hypothesis. For a dense set of ground pairs in \(M\), take in
the prefix extension the images of its members with prefix in
\(G_i\). This set is dense in the quotient product. Indeed below
any prefix lifting a proposed quotient condition the projections
of such refinements are dense, by splicing and ground density.
The image family belongs to \(N\). A member found in \(N\) has
a ground representative in \(N\) by elementarity, hence in \(M\).
Compatibility lifts by Lemma~\ref{splice}. Equivalently, decide
this representative and a common refinement below a stronger
prefix. This proves Proposition~\ref{masterprop} at \(i+1\).

\subsection{Comparing the traces at a limit}

Let \(\alpha\in M\) be a nonzero limit, \(q\) contain the model
trace, and \(\gamma=\sup(M\cap\alpha)\). This is a limit of
cofinality \(\omega\) with \(\gamma<\theta\), possibly \(\alpha\)
itself. The active set \(S_M\) of the model trace ends at \(\gamma\).
Fix a finite generating family of \(q\).

We find \(\beta\in M\cap\alpha\), \(0<\beta<\gamma\), and a
condition \(e\in M\) without extra data, weaker than \(q\), with
the following property for \(r\in M\cap\PP_\alpha\):
\begin{equation}\label{cut}
     r\le e,\quad r\restr\beta\text{ compatible with }q\restr\beta
               \quad\Longrightarrow\quad r\text{ compatible with }q .
\end{equation}
First take \(\beta\) above every level in \(M\) below \(\gamma\)
carrying extra data of \(q\). The level \(\gamma\) itself has no
extra data. For each generator with active set \(S\) such that
\(\sup(S\cap S_M)<\gamma\), increase \(\beta\) past that bound.
Only finitely many increases are needed. Every remaining generator
has level \(\gamma\) by closedness.

If such a generator has smaller height than the model trace,
its node \(x_\gamma\) at \(\gamma\) is a member of \(M\cap H_\gamma\)
by comparison there. In this case \(\gamma\in M\).
Indeed \(\gamma\) is a limit point of \(x_\gamma\cap\theta\)
by the definition of activity at a limit. The set of limit points
of this countable set of ordinals is countable and belongs to
\(M\), so all its elements are in \(M\). Thus the whole restriction
of this generator through \(\gamma\) belongs to \(M\), being
computed from \((\gamma,x_\gamma)\). Take for \(e\) the union of
these smaller restricted traces. It is a finite union in \(M\).

For \(r\) as in~\eqref{cut}, every active level of \(r\) is in
\(M\) and in \(S_M\), as in the proof that one can add the model
trace. At a common active level above \(\beta\) the smaller
\(q\)-nodes are already in \(e\), since height is constant along
a trace. Every \(r\)-node is strictly below the model node.
Thus the chains unite. The decorations of \(r\) are included
in the model node and tests look only downwards. There are no
\(q\)-extras at levels of \(r\) above \(\beta\), including levels
with just a block or bottom decoration. At levels unique to one
tail the checks persist over stronger prefixes. Uniting over the
common prefix strengthening now proves~\eqref{cut}.

For dense \(D_0\in M\) in \(\PP_\alpha\times U_0\), form in \(M\)
the following dense subset of \(\PP_\beta\times U_0\). Include
pairs whose prefix is incompatible with \(e\restr\beta\), and
all pairs \((r\restr\beta,t)\) with \((r,t)\in D_0\) and \(r\le e\).
For density in the compatible case first splice with \(e\),
then use \(D_0\). The restriction of the model trace is the model
trace through \(\beta\). The inductive assertion there gives a
pair in this dense set in \(M\) compatible with
\((q\restr\beta,s)\). The incompatible alternative is excluded
by \(q\le e\). Take a witnessing \((r,t)\in M\) by elementarity
and apply~\eqref{cut}. This finishes the limit proof and the
simultaneous induction.

\subsection{What the generic chains read}

\begin{proposition}\label{pathend}
The order \(\PP_\theta\) in \(V_1\) forces
\(\Psi\land\cc=\lambda\), preserves \(\omega_1\) and all cardinals
and cofinalities at least \(\theta\), and makes \(\theta=\omega_2\).
\end{proposition}

\begin{proof}
At level \(i+1\) the generic chain covers \(H_{i+1}\). For any
one element and condition take a model containing both and add
its trace. Thus the chain has order type \(\mu\) by its strictly
increasing heights and their coverage. It is continuous. Given a
node \(y\) and \(z\in y\), insert \(z\) in the decoration immediately
preceding \(y\) in the current finite chain, using bottom if
necessary. This is legal by inclusion. If \(y\) occurs at a
nonzero limit position in the generic chain, there must be an
intervening earlier node, which contains \(z\).

In the quotient at that level, below the occurrence of \(y\), any
test label may be added there with threshold bounding all current
lower heights and strictly below \(d(y)\). For each prefix system
\(C\) choose a label agreeing on~\eqref{rows}. At a limit node
the earlier heights tend to \(d(y)\) by continuity. The projected
generic chain therefore reads \(E\) for this \(C\). The same
chain works for all systems in the prefix extension, since the
quotient generic meets every one of these dense sets. At this
stage \(c_i\) has size \(\mu\), as do all the smaller uncountable
cuts. The block \(B_i\) gives the paths and certificates~\eqref{bit}
for every prefix real. These statements persist by bounded
verification and preservation of \(\mu\).

Every final real and ladder system occurs in a bounded prefix,
by the \(\theta\)-cc, bounded supports and regularity of \(\theta\).
Indeed \(\mu\) antichains deciding all entries use fewer than
\(\theta\) conditions. Their supports have a common bound, so the
complete prefix there suffices to recover the entries. Take a
stage past the appearance of both. The preceding reading
and path witnesses give \(\Psi\). As \(i<c_i\) for every \(i\),
the collapses are cofinal in \(\theta\), and the final chain
condition preserves \(\theta\) and larger cardinals and cofinalities.
The Cohen factor of the first block gives \(\lambda\) distinct
reals. Lemma~\ref{local} applied to the final proper order gives
the reverse inequality.
\end{proof}

Propositions~\ref{joint} and~\ref{pathend}, with the two
preparations of Section~\ref{trees} on the path side, prove the
forcing assertions of Theorem~\ref{moore}. In particular both
\(\Phi,\Psi\) hold already in \(W\) at the joint target.
For \(\lambda>\theta\) the random extension has \(\Phi\land D\)
and the path extension has \(\Psi\land\neg\CH\). This proves
Theorem~\ref{labels} except at \(\mu\).

\section{The two extensions with the continuum hypothesis}\label{ch}

Assume \(\theta\) is strongly inaccessible. We give two separate
iterations over the original ground. Only the one for \(P\)
will use measurables. For \(Q\) the three kinds of steps are
especially simple. Two write finite words, and the third collapses
a prescribed ordinal to size at most \(\mu\). There is no need to
know the size of \(2^{\aleph_1}\) or to start with \(\CH\).

We use two different preservation theorems of Asper\'o, Larson
and Moore. A totally proper forcing is proper and adds no reals,
equivalently in this context admits extensions bounding generic
filters on countable models. It adds no countable sequences of
ordinals, by countable covering and coding. A suitable tower
\((M_\xi:\xi<\alpha)\) consists of countable elementary models
of a common sufficiently large structure, continuous at limits,
with each preceding segment a member of the next model. We take
the posets with their defining data, which may be included as
tags. Genericity for the tower means genericity for every model
in it. The property of admitting such extensions of conditions
in the first model for every countable tower is
\((<\omega_1)\)-properness.

\subsection{Where measurability is used}

\begin{proposition}\label{firstch}
If \(\theta\) is also a limit of measurable cardinals, one can
force \(A\land\CH\), preserving
\(\mu\), making \(\theta=\omega_2\) and preserving all cardinals and
cofinalities at least \(\theta\).
\end{proposition}

\begin{proof}
First obtain \(\CH\) by the small countably closed forcing of
Section~\ref{trees} if needed. A tail of the measurables below
\(\theta\) survives. Indeed at any stage with a prefix of size
below \(\theta\), a ground measurable above that size remains
measurable. Present the forcing below the critical point and lift
the ultrapower embedding using the same generic filter. The
derived measure in the extension measures the new subsets as well.

In the resulting ground use a countable support iteration of
length \(\theta\). At stage \(i\) choose three increasing measurable
cardinals \(\kappa_0<\kappa_1<\kappa_2<\theta\) above \(i\) and
the size of the prefix presentation. Use the forcing of
\cite[\S4, pp.~21--22]{ALM} for one pair \(g,C\) with these cuts.
We recall exactly the inputs used. The step adds the codes for
the restrictions of \(g\) and a reflecting sequence witnessing
their reversed reading, collapsing \(\kappa_2\) to size \(\mu\).
The codes are chosen in the forcing, as in \cite[Remark~4.4]{ALM}.
Each of the three cuts has cofinality \(\mu\) after the
step. Its size becomes \(\mu\), and total properness of the
step precludes a new countable cofinal sequence. Thin to a
good filtration as in Section~\ref{mixed}. On the club used
there the original index is the height, so the code for the
restriction at that index is exactly the word required by \(A\).
By \cite[Lemmas~4.2 and~4.3]{ALM} the step is
\((<\omega_1)\)-semiproper and, over a totally proper prefix,
the two-step iteration is \(1\)-semi-complete in their
Definition~3.7. The collapse gives
\[
                    \PP_{i+1}\forces |\PP_i|\le\aleph_1
\]
for the actual presentation being iterated. Here \(1\)-semi-completeness is the lifting condition of
Section~\ref{lift} below with a two-model tower and semigeneric
lower bounds, which preserve the models' countable ordinals.
These are the three hypotheses of \cite[Theorem~3.10]{ALM} with parameter \(1\).
Apply it inductively at each length to get total properness.
We use the explicit countable support version in the discussion
immediately preceding their Theorem~3.8 on p.~14. We do not
apply Theorem~3.8 itself to countable supports.

The prefix size induction of Proposition~\ref{joint} applies.
The individual orders on countable sequences of subsets of
\(\kappa_2\) have size below \(\theta\) by remaining inaccessibility.
One can use the presentations by mixtures there throughout,
including for the size test just displayed. Equivalently, when
taking names one chooses a set of representatives modulo forced
equality, with a default top. Every total name is represented.
The final \(\theta\)-cc follows by the same support argument.
There are fewer than \(\theta\) names per bounded prefix for
subsets of \(\mu\) and ladder systems in the indicated presentations.
Schedule each pair later, replacing conditionally invalid inputs
off their validity event by a fixed instance. Every final pair
appears by bounded capture. The readings persist since \(\mu\)
is preserved. Their triples, once collapsed to size \(\mu\),
stay below \(\omega_2\). The cofinal collapses give
\(\theta=\omega_2\), and total properness retains \(\CH\).
\end{proof}

This completes the case of \(P\) with \(\CH\). We start again
in \(V\) for \(Q\). In fact \(A\) must fail in any model of
\(B\land\CH\), by Lemma~\ref{alm}.

\subsection{One forcing for two kinds of words}

Fix \(C\) and nonempty sets \(Z_\delta\subseteq 2^\omega\)
for \(\delta\in\lad\). Let \(T(C,Z)\) consist of all maps
\(q:\eta\to 2^{<\omega}\), \(\eta<\mu\), such that at every
\(\delta\in\lad\) with \(\delta\le\eta\), the words along
\(C_\delta\) write a real in \(Z_\delta\). Order by end extension.
The two applications use the following choices.
\begin{itemize}
\item For \(U\), given \(X\), take the reals with \(X_\delta\)
as one of their columns.
\item For \(B\), given a triple and a good filtration, take the
diagrams in Section~\ref{mixed} for which \(d(N)>\delta\).
These exist by choosing a limit node sufficiently far along the
filtration and a cofinal sequence below its index.
\end{itemize}
The order has size at most \(\cc\), is closed under initial
segments and allows finite changes. Lengths above any given
countable ordinal are dense. To extend from \(\eta\) to
\(\eta'>\eta\), enumerate the limits in \((\eta,\eta']\) in
order type at most \(\omega\). For each in turn write increasingly
long prefixes of a chosen real in \(Z_\delta\) along its ladder,
omitting points below \(\eta\) and points already used.
Only finitely many are lost, since distinct ladders have finite
intersection. Fill remaining positions arbitrarily. The generic
union therefore gives the required function. In the diagram case
each written real already has witnesses in the model of the step.

\begin{lemma}\label{tower}
\(T(C,Z)\) is \((<\omega_1)\)-proper.
\end{lemma}

\begin{proof}
We give the finite prescription argument, following
\cite[Lemmas~3.4--3.5]{ALM}. Let \(M\) be countable elementary,
\(\delta=M\cap\mu\) and \(q\in M\) a condition. Prescribe words
on a cofinal set \(D\subseteq\delta\) of order type \(\omega\)
beyond the domain of \(q\), allowing finitely many additional
compatible prescriptions on unused positions. There is a descending
sequence of internal conditions starting with \(q\), meeting all
dense sets in \(M\), whose union has length \(\delta\) and respects
the prescriptions. For one dense set \(E_0\in M\) take in \(M\)
a countable elementary submodel \(L\) of an intermediate structure,
with the current condition, the order and \(E_0\) all in \(L\).
Below \(\nu=L\cap\mu\) there are only finitely many remaining
prescriptions. This finite data belongs to \(L\). In \(L\) extend
past them, make the finite changes, then extend into \(E_0\).
The result has length below \(\nu\), so no further prescribed
point has been crossed. Repeat, including dense length requirements.
Only closure of \(L\) under witnesses for these extensions and
finite operations was needed. The union satisfies all tests below
\(\delta\), and is a condition if the test at \(\delta\) holds.

For a tower \((M_\xi:\xi\le\alpha)\) put
\(\delta_\xi=M_\xi\cap\mu\). We induct on \(\alpha\), obtaining
an extension of length \(\delta_\alpha\) with initial segments in
each model meeting its dense sets, while respecting any prescribed
finite set of words at unused positions below \(\delta_\alpha\).
For \(\alpha=0\) use the preceding construction, prescribing
increasingly long prefixes of any \(z\in Z_{\delta_0}\) on
a tail of \(C_{\delta_0}\) past the finite prescriptions.
At a successor take the earlier solution inside \(M_\alpha\)
by elementarity, with the finite prescriptions below its length.
Apply the one-model argument to continue it, handling the
remaining prescriptions and the top ladder. The earlier tower
and the relevant finite data belong to \(M_\alpha\).

At a limit take \(\alpha_n\) strictly increasing to \(\alpha\).
Prescribe the top ladder as before, ignoring finite conflicts
in favor of the given prescriptions. Apply induction first
through \(\alpha_0\), then on the successive segments
\((\alpha_n,\alpha_{n+1}]\), starting each with the preceding
condition. At a step ending at \(\alpha_n\) choose the result
in \(M_{\alpha_n+1}\) by elementarity. The initial segment of
the tower is there, as are the starting condition and the finitely
many needed prescriptions below \(\delta_{\alpha_n}\). The
segments have last index in their enumeration below \(\alpha\).
The union meets the dense sets also of \(M_\alpha\) by continuity
and passes the top test by construction. Towers of limit length
without a last model can be extended by their union.
\end{proof}

\subsection{One lift for all lower bounds}\label{lift}

For a totally proper prefix \(\PP\) which is \((<\omega_1)\)-proper,
we use \(\omega\)-completeness of a two-step iteration in the sense
of \cite[Definition~3.2]{ALM}. Given a suitable tower
\((N_i:i<\omega)\), a generic filter \(G\subseteq\PP\cap N_0\)
for \(N_0\), and \((p,\dot q)\in N_0\) with \(p\in G\), one must
find a single generic lift \(G^*\) on the two steps in \(N_0\),
containing this pair and projecting to \(G\). Every tower-generic
lower bound \(r\) of \(G\) must force a lower bound for the lifted
quotient filter. In particular the choice of the lift precedes
the choice of \(r\).

\begin{lemma}\label{complete}
For either of the two specified choices of \(Z\), made from
names in the prefix forcing \(\PP\), the iteration \(\PP*T(\dot C,\dot Z)\) is
\(\omega\)-complete under these prefix hypotheses. The same holds
for the step collapsing a nonzero ordinal \(i\) by countable
initial segments of a map from \(\mu\) onto \(i\).
\end{lemma}

\begin{proof}
Set \(\delta_j=N_j\cap\mu\), \(\delta=\delta_0\).
In the word cases \(G\) decides \(\dot q\) to be a sequence
\(q\in N_0\) of length below \(\delta\), since the prefix adds
no reals. We first find one real \(z\) in the ground such that
\[
      r\forces z\in\dot Z_\delta
      \quad\text{for every tower-generic lower bound }r\text{ of }G .
\]
For lists, take \(z\) whose columns enumerate the reals of \(N_1\).
Indeed \(\delta\in N_1\) since \(N_0\in N_1\). The name
\(\dot X_\delta\) belongs to \(N_1\) and is forced to have a ground
value. Apply \(N_1\)-genericity to a maximal antichain deciding
that value. Thus \(r\forces\dot X_\delta\in N_1\cap 2^\omega\).
Different lower bounds can give different columns.

For diagrams we spell out the argument of
\cite[Lemma~3.6]{ALM}. The filter \(G\) decides the ordinal
triple \(a,b,c\) in \(N_0\). Put
\[
       X_j=N_j\cap c,\qquad \nu=\sup_{j<\omega}\delta_j,
       \qquad N=\bigcup_{j<\omega} X_j .
\]
The heights \(\delta_j\) increase strictly, so \(d(N)=\nu>\delta\).
Use any of the specified numberings of \(N\) to code these fixed
sets by \(z\). Every such \(r\) forces
\[
          \dot Y_{\delta_j}=X_j\quad(j<\omega),\qquad
          \dot Y_\nu=N .
\]
To see this, in a generic extension containing \(r\) the model
\(N_j[G_{\PP}]\) has the same ordinals as \(N_j\), by master
genericity. Each earlier node belongs to that model and is countable
there, so is included in \(X_j\). Conversely, each element of
\(X_j\) is covered at some index in the model by elementarity.
Use continuity first at \(\delta_j\), then at \(\nu\). This
establishes the required diagram before the lower bound is chosen.

In both cases \(r\forces\dot C_\delta\in N_1\cap{}^\omega\delta\),
by the same antichain argument, coding a ladder by a real with
an enumeration of \(\delta\) in \(N_1\).

Choose a cofinal set \(D\subseteq\delta\) of order type \(\omega\)
beyond the domain of \(q\), almost containing every ladder on
\(\delta\) in \(N_1\). Enumerate those ladders and take from the
\(n\)th its tail above the \(n\)th term of one fixed increasing
cofinal sequence beyond the domain. The union meets every bounded
initial segment in a finite set and contains the required tails.
Prescribe on \(D\) successively longer prefixes of \(z\).

Collapse \(N_0\) and interpret the prefix names there by the
image of \(G\). The internal conditions of the word forcing
are actual countable sequences of words of length below \(\delta\).
Apply the first paragraph of Lemma~\ref{tower} to the internal
order, with the external prescriptions on \(D\). Here is the detail needed inside
the collapse. For each internal dense set and current condition
the internal model supplies a countable set of conditions
and ordinals closed under witnesses to length extension, finite
changes and extension into that dense set. Take it also closed
under enumerations of its countable ordinals, successors and
lengths. Its ordinals below the internal \(\omega_1\) have
supremum strictly below \(\delta\), since the model regards it
as countable. The finite prescriptions below this supremum
can therefore be met inside that set, exactly as in the one-model
argument. Meeting all internal dense sets produces a quotient
generic over the collapsed model. Pull it back to a filter \(G^*\)
on pairs in \(N_0\) by requiring that the first coordinate belong to
\(G\) and the interpretation of the second belong to this quotient
filter. A dense set of pairs in \(N_0\) projects over \(G\) to a
dense set in the internal quotient, by the forcing theorem there.
Thus \(G^*\) is generic for \(N_0\), contains the prescribed pair
and projects to \(G\).

For any \(r\) as above, in a generic extension containing \(r\)
the internal conditions agree with their actual interpretations,
by the dense decisions of countable ground sequences in \(G\).
The union of the lifted conditions has length \(\delta\), passes
all earlier tests by its initial segments, and writes \(z\) along
the actual \(\dot C_\delta\) by almost containment. Since
\(z\) belongs to the actual \(\dot Z_\delta\), the union is
the required lower bound in either case. The construction of \(G^*\) did not use the existence of
any particular \(r\).

For the collapse take an ordinary generic lift over the collapsed
model with no prescriptions. For any such \(r\) the interpreted
quotient filter is countable and directed, and the union of its
initial segments is a lower bound. This also covers the trivial
step. The collapse itself is \((<\omega_1)\)-proper by countable
closure. Explicitly, along a countable tower meet each model's
dense sets by a descending sequence in that model, taking its
union in the next model. At limit blocks use the same induction
on the length of a tower as in Lemma~\ref{tower}, with no
prescriptions and with unions always legal.
\end{proof}

\subsection{Forcing \(Q\) with \(\CH\) directly}

\begin{proposition}\label{secondch}
For every strongly inaccessible \(\theta\) there is a totally proper
\(\theta\)-cc forcing of size \(\theta\) which makes \(\theta=\omega_2\)
and forces \(B\land U\land\CH\). It preserves \(\omega_1\) and all
cardinals and cofinalities at least \(\theta\).
\end{proposition}

\begin{proof}
Over the given universe use a countable support iteration
\((\PP_i:i\le\theta)\). Reserve cofinally many stages \(i\)
for the countably closed collapse of \(i\) to size at most \(\mu\).
At the other stages use one of the two orders \(T(C,Z)\) for a
scheduled request in the prefix extension. Off the event of
validity use a fixed request of the same kind. Such instances
exist in every prefix, for example by taking the three cuts
\(\mu\cdot 2,\mu\cdot 3,\mu\cdot 4\) and thinning a covering
chain as in Section~\ref{mixed}.

\headerline{Preservation}
Induct on the length, including \(\theta\).
Each step is \((<\omega_1)\)-proper by Lemmas~\ref{tower}
and~\ref{complete}. By countable support preservation
\cite[Chapter~V, Theorem~3.5]{Shelah} (see also
\cite[proof of Corollary~2.7]{AFMS}) the prefixes are
\((<\omega_1)\)-proper. At a successor use total properness of
the prefix to obtain the common lift of Lemma~\ref{complete}.
Thus at each length all preceding two-step iterations are
\(\omega\)-complete. The countable support theorem
\cite[Theorem~3.3]{ALM} with \(\eta=\omega\) gives total
properness at that length. In particular, even at a limit of
countable cofinality no new real appears.

\headerline{Size and scheduling}
At any bounded stage the prefix has size below \(\theta\) in
the presentations of Proposition~\ref{joint}. Indeed it leaves
\(\theta\) inaccessible, and the size bounds for the two word
orders and the collapse are respectively \(\cc\) and at most
\((|i|+\aleph_0)^{\aleph_0}\) in the prefix extension. Mixtures
of labels and countable supports therefore give the same induction
as there. At \(\theta\) the supports are bounded, and the
\(\Delta\)-system argument there gives the \(\theta\)-cc. The
presentation has size at most \(\theta\), and conditions supported
at distinct nontrivial collapse coordinates give the reverse
bound. The collapses make every nonzero
ordinal below \(\theta\) a surjective image of \(\mu\).
Thus \(\theta=\omega_2\), with the asserted preservation.

Here is why the schedule can handle the changing \(\omega_2\).
In the final model an input to \(U\) uses at most \(\mu\) bits.
For an input to \(B\), first fix the triple \(a,b,c<\theta\)
below a condition deciding it. Name the ladder and the relation
\(\{(\xi,x):x\in Y_\xi\}\) on \(\mu\times c\), including
enumerations certifying countability of the nodes. In the
ground these take fewer than \(\theta\) many antichains of size
less than \(\theta\). Their supports and that of the condition are
bounded in \(\theta\). Once past this bound and a collapse above
\(c\), the entire input is present with \(c<\omega_2\) of the
prefix. Validity is absolute from then on by the displayed
witnesses and preservation of \(\mu\). In particular the strict
increase of the four suprema along a covering sequence witnesses
the required cofinalities.

At each prefix there are fewer than \(\theta\) names of these
forms for any fixed \(c<\theta\), by the strong limit property.
There are only \(\theta\) choices of prefix and \(c\). Reserve
unboundedly many later slots for each choice and name number,
separately from the collapse slots, as in Proposition~\ref{joint}.
The argument below an arbitrary deciding condition shows that
every final request is served. Its response persists, since the
required diagrams, columns and words are checked by bounded
conditions. This proves \(B\land U\).

Finally \(\cc^V<\theta\). Some collapse makes the ground set of
reals have size at most \(\mu\), and total properness says these
are all the reals. Hence \(\CH\), independently of the initial
value of the continuum.
\end{proof}

\needspace{13\baselineskip}
\section{Ground cardinals and final positions}\label{assemble}

The table collects the constructions over \(V\). Only the
proof of \(P\) at \(\mu\) uses measurables. The middle row gives
a single model.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Ground target & For \(P\) & For \(Q\)\\
\midrule
\(\mu\) & \(A\), using measurables (Prop.~\ref{firstch})
       & \(B\land U\) directly (Prop.~\ref{secondch})\\[3pt]
\(\theta\) & \multicolumn{2}{c}{\(W\models\Phi\land\Psi\land D\)
                    \quad (Prop.~\ref{joint})}\\[3pt]
\(\lambda>\theta,\ \lambda^{\aleph_0}=\lambda\) &
Random reals over \(W\) (Prop.~\ref{joint}) &
Paths and readings (Prop.~\ref{pathend})\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Completion of the proof of Theorem~\ref{labels}]
At \(\mu\) use the independent iterations of Section~\ref{ch}.
At \(\theta\) use \(W\) itself. Above \(\theta\) use the further
random extension for \(P\) and the construction of
Sections~\ref{trees}--\ref{master} for \(Q\).
All these choices start from the same \(V\). Whenever a step has
been specified in an intermediate extension, the preceding order
forces its existence. Take a name by the maximum principle and
compose by the two-step iteration theorem. This gives actual set
forcings over \(V\), separately for the two conclusions.

All orders used in these compositions are proper in the universe
where used. If \(\mu\le\cf^V\lambda<\theta\), an old cofinal sequence
now has size \(\mu\). No new countable sequence can be cofinal by
the covering property in Lemma~\ref{local}. Thus the new cofinality
is \(\mu\), including when the old cofinality was already \(\mu\).
In each case the whole forcing has the \(\theta\)-cc.
Indeed each factor has this chain condition in its own universe
and a finite iteration preserves it. Thus all cardinals and all
cofinalities at least \(\theta\) are preserved.
\end{proof}

For GCH in \(V\) and \(\cf\lambda>\omega\), every countable
sequence in \(\lambda\) has bounded range and
\(\rho^{\aleph_0}\le 2^\rho=\rho^+\le\lambda\) for infinite
\(\rho<\lambda\). Thus \(\lambda^{\aleph_0}=\lambda\) for the high
targets in the statement. More generally the countable power
hypothesis is necessary for a ground target \(\lambda\ge\theta\)
if all cardinals from \(\theta\) on are preserved. Otherwise an
old injection of \(\lambda^+\) into \({}^\omega\lambda\) would
persist, although in the extension
\(\lambda^{\aleph_0}=\cc^{\aleph_0}=\cc=\lambda\).

\begin{proof}[Proof of Theorem~\ref{positions}]
The implications follow from Proposition~\ref{syntaxprop} and
Corollary~\ref{pfaproof}. At index \(1\) use
Proposition~\ref{secondch} for \(Q\), and, with the additional
hypothesis on measurables, Proposition~\ref{firstch} for \(P\).
At index \(2\) take the joint model. From now on let
\(\eta>2\) be a possible index in \(V\), and assume only that
\(\theta\) is strongly inaccessible. Write
\(\beta=\otp([2,\eta))\), so \(2+\beta=\eta\).
The cardinal \(\theta\) is \(\aleph_\theta\) in \(V\).
Theorem~\ref{labels} moves the index of \(\theta\) to \(2\)
and preserves every cardinal from \(\theta\) on. Thus
\(\aleph_{\theta+\beta}^V\) would be the right target if it had
the required countable power.

\headerline{Adjusting the powers}
Make a full-support iteration of length \(\beta\).
At step \(i\) compute
\(\kappa_i=\aleph_{\theta+i}\) in the current model. With partial
functions of size \(<\kappa_i^+\) from \(\kappa_i^+\) to the
current power set of \(\kappa_i\), force a surjection. This order
is \(<\kappa_i^+\)-closed. It preserves cardinals through
\(\kappa_i^+\) and adds no subsets of \(\kappa_i\).

Consider the whole tail starting at \(i\) in the model just before
that step. Every later closure bound is at least this fixed
\(\kappa_i^+\) as an ordinal, since forcing cannot turn a
noncardinal into a cardinal. The tail is
\(<\kappa_i^+\)-closed. Indeed, recursively along the full support,
once the lower prefix is constructed it forces the coordinate
names of a given descending sequence to be decreasing. Choose a
name for a lower bound there, using a default elsewhere. This
also proves the assertion by induction at intermediate limits,
so the fixed regular bound is preserved throughout. Thus the
cardinal at position \(\theta+i\) and its successor are protected
from stage \(i\) on, and in the adjusted ground
\(2^{\kappa_i}=\kappa_i^+\) for all \(i<\beta\).

At a limit index the cardinal is the supremum of the protected
earlier cardinals. This calculation does not require any bound
on the sizes of the initial iterations.

The whole iteration is \(<\theta^+\)-closed. It keeps \(\theta\)
inaccessible and preserves the measures below it, since there
are no new subsets of smaller cardinals, of their power sets,
or new short sequences of such subsets. If \(\beta\) is a nonzero
limit, it still has uncountable cofinality, as no countable
sequences were added. In that case
\(\kappa_\beta=\aleph_{\theta+\beta}\) in the adjusted ground is
a strong limit of uncountable cofinality and
\(\kappa_\beta^{\aleph_0}=\kappa_\beta\) by the bounded range
argument. If \(\beta=i+1\), then
\(\kappa_\beta=2^{\kappa_i}\) has the same countable power
immediately. We could now apply Theorem~\ref{labels} in the
adjusted ground. We give a product argument which chooses even
the high-target order in the original \(V\).

\headerline{Choosing both factors in the original ground}
Restrict the closed iteration to a cone deciding \(\kappa_\beta\)
as an ordinal \(\kappa\), and denote this cone by \(\JJ\).
Then \(\kappa>\theta\) is a ground cardinal, since a noncardinal
cannot become a cardinal. Put
\[
                  \lambda=(\kappa^{\aleph_0})^V .
\]
In \(V\) we have \(\lambda^{\aleph_0}=\lambda\). For the desired
\(S\in\{P,Q\}\) take the \(\theta\)-cc order \(\RR\) just
constructed for \(S\) at \(\lambda\). Use \(\JJ\times\RR\).

Read the product first with \(\JJ\) as the initial factor.
It adds no sequences of ordinals of length \(\le\theta\), so
\(\RR\) is still \(\theta\)-cc. The cardinal \(\kappa\) and the
whole interval of cardinals from \(\theta\) to \(\kappa\) in the
adjusted model therefore survive the product. Also \(\JJ\)
makes \(|\lambda|=\kappa\), since the ground functions from
\(\omega\) to \(\kappa\) are still exactly all such functions
and the adjusted countable power is \(\kappa\).

Read the product now with \(\RR\) first. We claim that the
ground order \(\JJ\) adds no sequences of ordinals of length
\(<\theta\) over \(V[G_{\RR}]\). Here is the usual proof of
Easton's lemma. Given an \(\RR\)-name for a dense open subset of
\(\JJ\) and a starting condition in \(\JJ\), build an antichain
in \(\RR\), decreasing the \(\JJ\)-condition as we go. As long as
the antichain is not maximal choose a condition incompatible with
all its members and strengthen it to force a particular extension
of the current \(\JJ\)-condition into the named set. Add the
strengthening to the antichain and use that extension from then
on. At limits take lower bounds in \(V\). The chain condition
stops the construction before \(\theta\), and a lower bound is
forced into the open set by maximality. Repeat for fewer than
\(\theta\) names, with lower bounds at limits and at the end.
This proves the claim.

Consequently \(\JJ\) preserves \(\mu\) and \(\theta=\omega_2\)
over the \(\RR\)-extension. It also preserves \(H(\theta)\).
An element of \(H(\theta)\) in the product extension can be
presented by a well-founded extensional relation on a smaller
ordinal with a distinguished point. The relation was already
present in the \(\RR\)-extension and its collapse is absolute.
Thus \(S\) still holds.
The bijection between \(\lambda\) and the reals in the
\(\RR\)-extension still lists exactly the reals, so the continuum
has size \(\kappa\) in the product. From the first factorization,
the interval of cardinals from \(\theta\) to \(\kappa\) has order
type \(\beta+1\). Hence \(\kappa=\aleph_{2+\beta}=\aleph_\eta\).
The index is the original ordinal, although the closed factor
may have collapsed larger ground cardinals.
\end{proof}

\section{Verification in Lean}\label{lean}

We verified Theorems~\ref{positions}, \ref{labels} and \ref{moore}
in Lean~4.36.0 using mathlib and an adaptation of the
\href{https://github.com/ianklatzco/flypitch/tree/ad649f89e9f3107b7e2ea97a58b2eafdfc80b815/flypitch4}{Lean~4 port}
of Flypitch~\cite{HanDoorn}. The proof uses ordinary satisfaction
for the implications and Boolean-valued models for the forcing
assertions. The module \texttt{PaperII.Final} contains the two main statements,
\href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/Final.lean#L73}{\texttt{PaperII.explicitModels}} for \(P,Q\) and
\href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/Final.lean#L145}{\texttt{PaperII.branchModels}} for \(\Phi,\Psi\).

\headerline{One choice of the sentences}
In \texttt{explicitModels} the two existential quantifiers for
the sentences precede every quantifier for a large cardinal,
a target or a forcing order. The witnesses are the formulas
in~\eqref{pair}. Each has two finite blocks of variables and a
bounded matrix, with \(\omega_1\) as its only named parameter.
The proof includes the coding properties of \(A,B\) and the
counting argument of Lemma~\ref{alm}. The lemma
\href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/Actual.lean#L25}{\texttt{PaperII.actualH}} identifies satisfaction over \(\HH\)
with evaluation of the relativized formula at the two sets
\(H(\omega_2)\) and \(\omega_1\). In this interpretation
\href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/Actual.lean#L53}{\texttt{PaperII.atH}} proves
\[
        \PFA\ \Longrightarrow\ P\land Q\
                    \Longrightarrow\ \cc=\aleph_2 .
\]

\headerline{The forcing witnesses}
For a sentence \(S\) and a ground cardinal \(\kappa\), a witness
includes a nonempty set forcing \(R\) with nontrivial Boolean
algebra of truth values. In the universe of names for this algebra,
every axiom of Flypitch's \(\ZFC\) has value one, and
\[
  \bigl\Vert (H(\omega_2),\in,\omega_1)\models S\bigr\Vert_R=1,
  \qquad
  \bigl\Vert 2^{\aleph_0}=\check{\kappa}\bigr\Vert_R=1.
\]
Here \(H(\omega_2)\) and \(\omega_1\) are internal to the Boolean model.
The proof also checks that \(\kappa\) remains a cardinal, that
\(\omega_1\) is preserved and that \(\theta\) becomes \(\omega_2\).
The separate assertions for \(P\) and \(Q\) allow different
orders. In \texttt{JointModel} the two witnesses share the same
\(R\), with \(\kappa=\theta\).

\headerline{The five constructions}
The table matches the ground targets of Section~\ref{assemble}
with theorems in the namespace \texttt{PaperII}. The last two
rows apply to \(\lambda>\theta\) with \(\lambda^{\aleph_0}=\lambda\).
\begin{center}
\small
\begin{tabular*}{.91\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Continuum & Sentence & Proof in the text & Lean theorem\\
\midrule
\(\aleph_1\) & \(P\) & Proposition~\ref{firstch} & \href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/SmallP.lean#L72}{\texttt{smallP}}\\[2pt]
\(\aleph_1\) & \(Q\) & Proposition~\ref{secondch} & \href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/SmallQ.lean#L48}{\texttt{smallQ}}\\[2pt]
\(\theta\) & \(P\land Q\) & Proposition~\ref{joint} & \href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/HighPathJoint.lean#L110}{\texttt{HighPath.joint\_model}}\\[2pt]
\(\lambda\) & \(P\) & Proposition~\ref{joint} & \href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/HighRandomFinal.lean#L13}{\texttt{HighRandom.above}}\\[2pt]
\(\lambda\) & \(Q\) & Proposition~\ref{pathend} & \href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/HighSecond.lean#L25}{\texttt{HighSecond.above}}\\
\bottomrule
\end{tabular*}
\end{center}
Only \href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/SmallP.lean#L72}{\texttt{smallP}} uses measurables unbounded in \(\theta\).
The other four constructions use strong inaccessibility alone.
In particular, \texttt{qOnly} gives the full range of targets for
\(Q\) under this weaker hypothesis.

The formal and printed proofs sometimes differ. Proposition~\ref{firstch}
first arranges \(\CH\) and uses a preservation theorem of~\cite{ALM}.
In Lean the two iterations for \(\CH\) start in the original ground,
whatever the size of its continuum. The formal proofs establish
preservation by constructing extensions along countable towers of
models. For \(P\) the construction maintains semigenericity for
each model in the tower and genericity for a countable model
containing the tower and controlling the supports.

Above \(\theta\), the proof for \(P\) combines the prediction
argument on the random algebra with the branch bound. To handle
a name for a tree on a large cube, the choice of coordinates
for the smaller cube may depend on the generic for the initial
segment. For \(Q\) the proof includes the preparation of the trees
and the enumeration of histories. Neither upper construction
takes a prepared extension as a hypothesis.

\headerline{Two ways to specify the continuum}
In Theorem~\ref{labels}, \texttt{CardinalModel} uses the prescribed
ground cardinal itself. The proof preserves every cardinal at least
\(\theta\) and the cofinality of every ordinal of ground cofinality
at least \(\theta\). In Theorem~\ref{positions}, \texttt{PositionModel}
instead fixes the ordinal \(\eta\). The proof uses Boolean values to
describe the increasing enumeration of the infinite initial ordinals
through \(\kappa\) and verifies that \(\kappa\) occurs at index \(\eta\).
For \(\eta>2\), \href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/PaperII/ProductIndex.lean#L100}{\texttt{Product.at\_index}} combines a closed adjustment
with one of the two upper constructions. This distinction matters
when the adjustment collapses larger ground cardinals.

\headerline{Theorem~\ref{moore}}
Why is a separate proof needed? The sentence \(P\) can hold
with \(\CH\), whereas \(\Phi\) rules it out.
The proof of \texttt{branchModels} therefore returns to the
constructions before taking the disjunctions in~\eqref{pair}. The proofs \texttt{Branch.trees}
and \texttt{Branch.readings} give \(\Phi\) and \(\Psi\) respectively
above \(\theta\), and \texttt{Branch.both} gives both on one order
at \(\theta\). In addition to the ground targets of
Theorem~\ref{moore}, the proof gives each principle separately
at every possible final index \(\eta\ge2\).

\headerline{The formulation of \(\PFA\)}
Lean uses codes for conditions and dense sets. Let \(M\) be a
countable set of codes closed under a specified countable-valued
operation. The properness test asks that every condition coded
in \(M\) have an extension \(q\) such that, for each dense set
coded in \(M\), its members coded in \(M\) are predense below \(q\).
Ordinary \(\PFA\) suffices. Take \(M\) to be the trace of a countable
elementary model containing the coding maps and the operation.
The trace is closed, and injectivity of the condition coding
puts the corresponding conditions in the model. Thus \(q\) is
a master condition in the usual sense. Apply \(\PFA\) on the
specified cone.

\headerline{Proof files}
\url{https://github.com/SerafimBatzoglou/continuum-neutrality}\par
\noindent The \href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/VERIFICATION.md}{verification guide} and \href{https://github.com/SerafimBatzoglou/continuum-neutrality/blob/3484af06037d24fc8c985d366beb6a3044d786fb/REPLAY.txt}{replay record} accompany revision~\href{https://github.com/SerafimBatzoglou/continuum-neutrality/tree/3484af06037d24fc8c985d366beb6a3044d786fb}{\texttt{3484af06037d}}.

\needspace{11\baselineskip}
\headerline{Scope}
We use the forcing theorem externally to pass from Boolean value
one to truth in generic extensions. The Lean proofs establish
the semantic and Boolean-valued statements of the three theorems.
They do not formalize syntactic derivations in \(\ZFC\).
Corollary~\ref{two} is a separate deduction using the standard
forcing of \(\PFA\) from a supercompact.

\headerline{Checks}
Neither \texttt{explicitModels} nor \texttt{branchModels} takes
a forcing construction or a preservation theorem as a hypothesis.
A clean build compiled all 1,600 project modules. A separate audit
of 38,896 declarations found only the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The module
\texttt{PaperII.Final} and its imports passed fresh kernel replay.

\headerline{Contributions}
Serafim Batzoglou directed the investigation and requested the
generalization, formalization and manuscript. GPT~6.3 Astra in
OpenAI Codex developed the mathematical arguments, assisted with
the literature search, wrote the Lean proofs and drafted the
manuscript. OpenAI Codex also prepared this revision.
Independent human verification of the proofs is not claimed.

\needspace{10\baselineskip}
\pdfbookmark[1]{References}{refs}

\end{document}